\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.05in,top=1.12in,bottom=1.05in,includefoot,footskip=23pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[fontsize=11.2pt]{fontsize}
\usepackage[protrusion=false]{microtype}
\usepackage{booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.82em}{}{}
\makeatother
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{signs}{RGB}{0,102,100}
\definecolor{rows}{RGB}{153,63,27}
\definecolor{links}{RGB}{19,64,109}
\usepackage[colorlinks,linkcolor=links,citecolor=links,urlcolor=links]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Storage Capacity and Counting Entropy of the Binary Perceptron at Every Real Margin},
 pdfauthor={Dong Zhang},
 pdfsubject={Storage thresholds and subcritical counting entropy for random half-spaces on the discrete cube},
 pdfkeywords={binary perceptron, replica symmetry, storage capacity, counting entropy, margin},
 bookmarksopen=false,bookmarksdepth=2,linktoc=all}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\law}{\mathcal L}
\DeclareMathOperator{\sech}{sech}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{empty}
\vspace*{0.38in}
\begin{center}
{\huge\bfseries Storage Capacity and Counting Entropy\\[5pt]
of the Binary Perceptron\\[5pt]
at Every Real Margin\par}
\vspace{1.6em}
{\Large Dong Zhang\textsuperscript{\(\dagger\)}\par}
\vspace{.75em}
{\large Tianjin University, Tianjin, China\par}
\end{center}
\vspace{1.5em}
\begingroup
\let\small\normalsize
\begin{abstract}
At every fixed real margin, the storage capacity of the binary
perceptron is the load at which the replica-symmetric entropy
first vanishes. Below this threshold, the same entropy gives the
typical exponential growth rate of the number of solutions.
We prove the capacity prediction and the counting conjecture
for independent standardized pattern entries with a uniform
subgaussian bound, even when their distributions differ.

By comparing every overlap path with the same pair of martingales,
we reduce the optimization to one variable. Below capacity, the
unique optimal path is constant. We derive the exact stability
profile near capacity and classify all critical minimizers.

For a uniformly chosen solution below capacity, the empirical
field distribution converges to a mixture of truncated Gaussians.
At capacity, the same formula gives a common limit for all
signings whose average clipped deficit tends to zero.
\end{abstract}
\endgroup
\vfill
\begingroup
\footnotesize
\setlength{\parindent}{0pt}
\hrule width .32\linewidth height .4pt
\vspace{.55em}
\makebox[1em][l]{\textsuperscript{\(\dagger\)}}Corresponding author\quad Dong Zhang
(\href{mailto:yanyandreamer@tju.edu.cn}{\texttt{yanyandreamer@tju.edu.cn}})\par
\endgroup
\clearpage
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:model}

How many random half-spaces can we intersect before the last
vertex of $\{-1,1\}^N$ disappears? At zero margin the half-spaces
pass through the origin. If their $M$ normal vectors are independent
standard Gaussian vectors, each vertex survives with probability $2^{-M}$.
For $M=\lfloor0.9N\rfloor$, the expected number of survivors is
$2^{N-M}\ge 2^{0.1N}$, yet with high probability no vertex survives
\cite[Theorem~2]{AT}. The threshold is about $0.833$ constraints
per sign (Table~\ref{tab:static}).

In the binary perceptron, these vectors are called patterns.
The normalized inner product of a signing with a pattern is its
\emph{field} for that pattern. At margin $k$ every field must be at
least $k$. The load is $M/N$. The formulas for storage capacity
\cite[Eq.~(11) and Fig.~2]{KM} and for the counting entropy below
capacity \cite[Eq.~(1.8)]{DS} both involve a single overlap
parameter. Theorems~\ref{th:storage} and~\ref{th:count} establish
these formulas for every fixed real margin.

For Gaussian patterns at zero margin, the problem posed in
\cite[Research Problem~2.1.1, p.~152]{TalProblem} asks for the
threshold, an exponential bound on feasibility above it and the
counting entropy below it. Variational formulas over all overlap
paths answer these questions
\cite[Theorems~1.7--1.8 and p.~11]{FuSohn}.
Theorem~\ref{th:paths} shows why a constant path suffices at every
fixed margin and identifies all minimizers.

How close are the fields of a typical solution to the margin?
Theorem~\ref{th:fields} uses the same optimizer to identify their
empirical distribution below capacity. At capacity it controls
the fields of all near solutions. Figure~\ref{fig:roadmap} on
page~\pageref{fig:roadmap} maps out the proofs.

\subsection{Storage capacity and counting entropy}

Let $A=\Xi/\sqrt N$ have $M=M_N$ rows and $N$ columns, with
$M/N\to\alpha\in(0,\infty)$. The entries $\Xi_{ij}$, $1\le i\le M$ and
$1\le j\le N$, are independent and satisfy, for a fixed $K_0>0$,
\begin{equation}\label{eq:entries}
 \E\Xi_{ij}=0,\qquad \E\Xi_{ij}^2=1,\qquad
 \sup_{N,i,j}\E\exp(\Xi_{ij}^2/K_0^2)\le2 .
\end{equation}
The laws may vary with the row, column and dimension. A signing
$s\in\{-1,1\}^N$ has field vector $As$. At a fixed margin
$k\in\R$ the number of solutions is
\[
 \mathcal N_N(k)=\#\{s\in\{-1,1\}^N:As\ge k\one\},
\]
where the inequality holds coordinatewise and $\one$ denotes
the vector of ones. We call $a(k)$ the storage threshold if
$\Pr\{\mathcal N_N(k)>0\}$ tends to one for $\alpha<a(k)$ and to
zero for $\alpha>a(k)$. An event holds with high probability if
its probability tends to one as $N\to\infty$.

Let $G$ be standard normal with density $\varphi$ and distribution
function $\Phi$, and let $G'$ be an independent copy. Logarithms
are natural unless indicated. Write $y_+=\max(y,0)$, applied
coordinatewise to vectors, and $\one_E$ for the indicator of
an event $E$. Positive constants $c,C$ may change from line to
line and are independent of $N$.

For an overlap parameter $0\le q<1$ define
\begin{equation}\label{eq:BL}
 \begin{aligned}
 B(q)&=\sup_{u\ge0}\left\{\E\log(2\cosh(uG))-\tfrac12(1-q)u^2\right\},\\
 L_k(q)&=-\E\log\Phi\left(\frac{\sqrt q\,G-k}{\sqrt{1-q}}\right).
 \end{aligned}
\end{equation}
In $L_k(q)$ the overlap $q$ is the variance of the Gaussian shift
$\sqrt q\,G$. The remaining variance $1-q$ enters the conditional
probability of meeting the margin. Balancing the spin term $B(q)$
against the cost $L_k(q)$ per constraint gives the candidate threshold
\begin{equation}\label{eq:gamma}
 \gamma_k=\inf_{0\le q<1}\frac{B(q)}{L_k(q)} .
\end{equation}

An overlap path is a nondecreasing right-continuous function
$Q:[0,1]\to[0,1]$ with $Q(1)=1$. We call its argument the rank.
We identify paths that agree almost everywhere and specify
constant paths by their value on $[0,1)$.

\begin{theorem}[Exact storage capacity]\label{th:storage}
For independent entries satisfying \eqref{eq:entries} and every
fixed $k\in\R$, the storage threshold is
\begin{equation}\label{eq:static}
 \boxed{\displaystyle a(k)=\gamma_k=\min_{0\le q<1}\frac{B(q)}{L_k(q)} .}
\end{equation}
If $\alpha<\gamma_k$, there is a fixed $b>0$ such that with high
probability some signing satisfies $As\ge(k+b)\one$.
If $\alpha>\gamma_k$, the minimum average clipped deficit
exceeds a positive constant with high probability. For some
$c>0$ and all large $N$,
\begin{equation}\label{eq:exclusion}
 \Pr\left\{\min_{s\in\{-1,1\}^N}\frac1M
          \sum_{i=1}^M\min\{1,(k-(As)_i)_+\}\le c\right\}
 \le e^{-cN}.
\end{equation}
The ratio has a unique minimizer $q(k)\in(0,1)$. The path
$Q\equiv q(k)$ on $[0,1)$ attains the infimum in the Gaussian
capacity formula \cite[Theorem~1.8]{FuSohn}.
\end{theorem}

Below capacity we minimize the difference between the spin term
and the total constraint cost.

\begin{theorem}[Counting entropy below capacity]\label{th:count}
In the setting of Theorem~\ref{th:storage}, if $0<\alpha<\gamma_k$, then
\begin{equation}\label{eq:count}
 \frac1N\log \mathcal N_N(k)\ \xrightarrow{\mathbb P}\
 \Sigma_k(\alpha):=\min_{0\le q<1}\{B(q)-\alpha L_k(q)\}>0,
 \qquad \log 0=-\infty .
\end{equation}
The arrow denotes convergence in probability. The minimizer is unique and belongs to $(0,1)$.
\end{theorem}

For Gaussian entries the expected count $2^N\Phi(-k)^M$ has
exponent $B(0)-\alpha L_k(0)=\log 2+\alpha\log\Phi(-k)$.
Thus the first moment corresponds to the trial $q=0$.
The minimizer in \eqref{eq:count} is positive, so the typical
exponent is strictly smaller at every positive subcritical load.
At $k=0$, $B(0)=L_0(0)=\log 2$, explaining why the first moment
gives only the upper bound of one constraint per sign.

At negative margins even loads well above one can be feasible.
The threshold falls from about $3.79$ at $k=-1$ to $0.27$ at
$k=1$ (Table~\ref{tab:static}). Section~\ref{sec:response} shows
that it decreases strictly and analytically with $k$, while
$q(k)$ increases strictly from zero to one.

We use $\tau$ for the load in the variational problem and
$\alpha$ for the limiting ratio $M/N$. For $0<\tau\le\gamma_k$
write $q_\tau(k)$ for the minimizer of $B-\tau L_k$.
Since $L_k>0$, the minimum first reaches zero at $\tau=\gamma_k$,
where $q_{\gamma_k}(k)=q(k)$. This defines
$\Sigma_k(\gamma_k)=0$. The feasibility probability for
$M_N=\lfloor\gamma_k N\rfloor$ remains open.

\subsection{Optimal paths below and at capacity}

In our normalization, the Gaussian variational formula \cite{FuSohn}
assigns to the half-line $[k,\infty)$ at load $\tau$ the objective
\[
 \mathcal F_{\tau,k}(Q)=\mathcal S(Q)+\tau V_{\infty,k}(Q).
\]
The spin cost $\mathcal S$ accounts for the choice of signs and
$V_{\infty,k}$ is the contribution of one hard constraint.
Section~\ref{sec:pressure} gives the spin and row recursions,
and Section~\ref{sec:fullpaths} defines the hard-constraint limit.

On a constant path $p<1$ the two terms reduce to
$\mathcal S(p)=B(p)$ and $V_{\infty,k}(p)=-L_k(p)$.
Thus $q_\tau(k)$ gives the best constant trial. To justify the
scalar formula we must prove
$\mathcal F_{\tau,k}(Q)\ge\Sigma_k(\tau)$ for every path $Q$
of finite spin cost.

For $0\le p<1$, measure the deviation from a constant path by
\[
 I_p(Q)=\int_0^1\left[(p-Q(u))_+^2+
                  \frac{(Q(u)-p)_+^2}{(1-p)^2}\right]du .
\]
The normalization assigns unit cost to a rank at overlap one.
For $0<r\le1$ let $Q_{p,r}$ equal $p$ below rank $r$ and one
thereafter. Thus $I_p(Q_{p,r})=1-r$.

\begin{theorem}[Sharp stability and critical minimizers]\label{th:paths}
Fix $k\in\R$. All paths below have finite spin cost, and
$q=q_\tau(k)$, $\Sigma=\Sigma_k(\tau)$.

\smallskip\noindent
\emph{Below capacity.} For $0<\tau<\gamma_k$,
\begin{equation}\label{eq:quadratic}
 \mathcal F_{\tau,k}(Q)-\Sigma
 \ \ge\ C_{\rm opt}(\tau,k) I_q(Q),\qquad
 \frac{\Sigma}{4\log2}\le C_{\rm opt}(\tau,k)\le\Sigma ,
\end{equation}
where $C_{\rm opt}$ is the largest coefficient valid for all $Q$.
The constant path $q$ is the unique minimizer and every minimizing
sequence converges to it in $L^2$. The lower bound is sharp
uniformly in the load, since
$\lim_{\tau\downarrow0} C_{\rm opt}(\tau,k)/\Sigma_k(\tau)=1/(4\log2)$.

\smallskip\noindent
\emph{At capacity.} At $\tau=\gamma_k$ the minimum of
$\mathcal F_{\gamma_k,k}$ is zero. The minimizers of both this
objective and the ratio $\mathcal S/(-V_{\infty,k})$ are exactly
\begin{equation}\label{eq:criticalfamily}
 Q_{q(k),r}(u)=
 \begin{cases}
 q(k),&0\le u<r,\\
 1,&r\le u\le1 ,
 \end{cases}
 \qquad 0<r\le1 .
\end{equation}

\noindent
\emph{Exact profile near capacity.} There exist
$\delta_k\in(0,\gamma_k)$ and $c_k>0$ such that for
$\gamma_k-\delta_k\le\tau\le\gamma_k$ and $I=I_q(Q)$,
\begin{equation}\label{eq:profile-gap}
 \mathcal F_{\tau,k}(Q)-\Sigma\ \ge\
 \frac{\Sigma I}{1-I}
 +c_k\inf_{0<r\le1}\|Q-Q_{q,r}\|_2^2 .
\end{equation}
Here $I<1$. For each $0\le x<1$,
\begin{equation}\label{eq:profile}
 \boxed{\displaystyle
 \min_{Q:\, I_q(Q)=x}\{\mathcal F_{\tau,k}(Q)-\Sigma\}
    =\frac{\Sigma x}{1-x}.}
\end{equation}
The unique path attaining this minimum is $Q_{q,1-x}$.
In particular $C_{\rm opt}(\tau,k)=\Sigma_k(\tau)$ throughout
$\gamma_k-\delta_k\le\tau<\gamma_k$.
\end{theorem}

Thus the cost of changing the jump rank vanishes with the entropy.
The cost of moving away from the whole family stays bounded below
by a fixed multiple of the squared distance.

\subsection{Fields of solutions and near solutions}\label{sec:field-intro}

For $0\le q<1$, draw $H\sim N(0,q)$. Given $H=h$, sample
from $N(h,1-q)$ truncated to $[k,\infty)$. The empirical field
law of $s$ and the resulting mixture are, respectively,
\begin{equation}\label{eq:field-laws}
 \nu_s=\frac1M\sum_{i=1}^M\delta_{(As)_i},\qquad
 \pi_{k,q}=\int_\R\law(h+\sqrt{1-q}\,G'\mid h+\sqrt{1-q}\,G'\ge k)
                        \,N(0,q)(dh).
\end{equation}
where $\delta_y$ is unit mass at $y$ and $\law$ denotes the law
of a random variable. Truncation at each fixed $h$ leaves the
mixing law of $H$ unchanged.

The replica-symmetric cavity calculation for an added pattern
\cite[Eqs.~(11)--(14), p.~2184]{MezardCavity} yields this mixture
upon setting $q_1=1$, $q_0=q$, $K=k$ and taking $\beta\to\infty$.
For Gaussian patterns, the empirical field law under the spin prior
satisfies a quenched large-deviation principle
\cite[Theorem~1.5]{FuSohn}. Theorem~\ref{th:fields} gives a
quantitative bound for a uniformly chosen solution below capacity
and controls all near solutions at capacity.

Write $\nu f=\int f\,d\nu$ and $\ell_k(y)=\min\{1,(k-y)_+\}$.
Thus $\nu_s\ell_k$ is the average clipped deficit in
\eqref{eq:exclusion}. For laws with finite first moments write
$W_1(\nu,\pi)=\sup_f(\nu f-\pi f)$, the Wasserstein distance
where the supremum runs over all $1$-Lipschitz functions on $\R$.

\begin{theorem}[Empirical field law]\label{th:fields}
Under the assumptions of Theorem~\ref{th:storage}, let
$0<\alpha\le\gamma_k$, $q=q_\alpha(k)$ and $\pi=\pi_{k,q}$.
For each $w,\epsilon>0$ there exists $\delta>0$ such that, with
high probability,
\begin{equation}\label{eq:field-count}
 \frac1N\log\#\{s\in\{-1,1\}^N:\nu_s\ell_k\le\delta,\
               W_1(\nu_s,\pi)\ge w\}
 \le\Sigma_k(\alpha)-\frac{\alpha w^2}{2(1-q)}+\epsilon .
\end{equation}
For $\alpha<\gamma_k$, draw $s$ uniformly among the solutions
given a feasible matrix $A$. For each $w,\epsilon>0$, with high
probability over $A$,
\begin{equation}\label{eq:uniform-fields}
 \Pr_s\{W_1(\nu_s,\pi)\ge w\mid A\}
 \le \exp\left[-N\left(\frac{\alpha w^2}{2(1-q)}-\epsilon\right)\right].
\end{equation}
At $\alpha=\gamma_k$, for every $w>0$ there is a $\delta>0$ such
that with high probability \emph{every} signing with
$\nu_s\ell_k\le\delta$ satisfies $W_1(\nu_s,\pi)<w$.
\end{theorem}

For fixed $w$, a diagonal choice of tolerances replaces $\epsilon$
in \eqref{eq:uniform-fields} by a deterministic $o(1)$.
The critical assertion applies even when there is no exact solution.
Indeed, $\min_s\nu_s\ell_k\to0$ in probability at capacity. For
each fixed $0<\zeta<1$, Theorem~\ref{th:storage} lets us satisfy
the first $\lfloor(1-\zeta)M\rfloor$ rows with high probability.
The remaining rows contribute at most $\zeta+1/M$.

\clearpage
\begin{figure}[p]
\subsection*{Proof roadmap}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\addcontentsline{toc}{subsection}{Proof roadmap}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\newcommand{\rsec}[1]{\S\ref{#1}}
\newcommand{\rsecs}[2]{\S\S\ref{#1}--\ref{#2}}
\newcommand{\rtitle}[3]{{\color{#1}\bfseries #2}\hfill #3\par\smallskip}
\newcommand{\rhalf}[5]{%
  \fill[#3!5] (#1,#2) rectangle ++(7.75,-#4);
  \draw[#3,line width=1.05pt] (#1,#2) -- ++(7.75,0);
  \node[anchor=north west,text width=7.23cm] at (#1+.25,#2-.20) {#5};}
\newcommand{\rwide}[3]{%
  \fill[links!5] (0,#1) rectangle ++(16.02,-#2);
  \draw[links,line width=1.05pt] (0,#1) -- ++(16.02,0);
  \node[anchor=north west,text width=15.48cm] at (.28,#1-.20) {#3};}
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=1cm,y=1cm,
 every node/.style={inner sep=0pt,outer sep=0pt,align=left,font=\normalsize},
 proofarrow/.style={-{Stealth[length=4.5pt,width=4.6pt]},line width=.82pt,links!80}]
\rwide{0}{3.18}{%
 \rtitle{links}{The candidate from constant paths}{\rsec{sec:pressure}\quad Eqs.~\eqref{eq:static} and~\eqref{eq:count}}
 Penalize violations and test constant paths in the Gaussian pressure formula.
 Sending the penalty to infinity gives the candidate values for $0<\tau\le\gamma_k$,
 \[
  \Sigma_k(\tau)=\min_{0\le q<1}\{B(q)-\tau L_k(q)\},\qquad
  \gamma_k=\min_{0\le q<1}\frac{B(q)}{L_k(q)} .
 \]}
\foreach \x in {3.875,12.145} {
 \draw[proofarrow] (\x,-3.20) -- (\x,-3.49);
 \draw[proofarrow] (\x,-6.37) -- (\x,-6.82);
 \draw[proofarrow] (\x,-9.52) -- (\x,-9.97);}
\rhalf{0}{-3.54}{signs}{2.81}{%
 \rtitle{signs}{The spin martingale}{\rsec{sec:spin-process}}
 Choose the clock of a martingale ending at a fair sign so that
 its variance equals time. Its cost controls the spin term from below.}
\rhalf{8.27}{-3.54}{rows}{2.81}{%
 \rtitle{rows}{The row martingale}{\rsec{sec:row-process}}
 At the optimal overlap, condition the Brownian path to end above
 the margin. The conditional mean of its endpoint is the row martingale.}
\rwide{-6.87}{2.63}{%
 \rtitle{links}{Why no path improves the value}{\rsecs{sec:scalar}{sec:paths}\quad Proposition~\ref{prop:full}}
 Each trial path supplies a common concave weight for the two costs.
 Comparing their decay rates gives a lower bound for every path.
 The best constant path attains it. The minimum first vanishes
 at the storage threshold.}
\rhalf{0}{-10.02}{signs}{3.75}{%
 \rtitle{signs}{Optimal paths}{Theorem~\ref{th:paths}}
 The terms left in the bound give uniqueness below capacity, the
 exact stability profile near capacity and the full set of critical
 minimizers.\par\smallskip
 \rsec{sec:equality}\quad Eqs.~\eqref{eq:criticalfamily}--\eqref{eq:profile}}
\rhalf{8.27}{-10.02}{rows}{3.75}{%
 \rtitle{rows}{Exact solutions}{Theorems~\ref{th:storage} and~\ref{th:count}}
 Above capacity, rule out solutions via the pressure bound. Below it,
 start at a larger margin. Bound the loss in repair by the size of a
 Hamming ball.\par\smallskip
 \rsec{sec:feasibility}\quad Appendix~\ref{sec:repair}}
\node[anchor=west,font=\normalsize\bfseries] at (0,-14.36) {What the optimal overlap tells us about the fields};
\rwide{-14.84}{3.92}{%
 \rtitle{links}{The empirical field distribution}{\rsec{sec:field-proof}\quad Theorem~\ref{th:fields}}
 Give extra weight to atypical fields. Below capacity, divide the resulting
 count by the number of solutions. At capacity, the bound excludes all
 near solutions with atypical fields.\par\medskip
 \rtitle{links}{How capacity changes with the margin}{\rsec{sec:response}\quad Theorem~\ref{th:slope}}
 The density at the constraint boundary determines the derivative of
 capacity. The stability estimate keeps the scalar curvature positive
 even at the threshold.}
\end{tikzpicture}}
\par
\endgroup
\caption{One pair of martingales suffices for every trial path.
For the capacity and counting formulas alone, proceed from
Section~\ref{sec:fullpaths} directly to Section~\ref{sec:feasibility}.}
\label{fig:roadmap}
\end{figure}
\clearpage
\subsection{Why one overlap suffices}

Fix $0<\tau\le\gamma_k$ and let $q$ minimize $B-\tau L_k$.
Stationarity at $q$ lets us construct two martingales before
choosing a trial path. One ends at a fair sign and the other in
$[k,\infty)$ with law $\pi_{k,q}$. Up to time $q$ their integrated
costs agree once we include the initial displacement of the row
process. At $q$ the remaining spin cost minus the remaining row
cost is $\Delta=2\Sigma_k(\tau)$, which vanishes at capacity.

Both Gaussian recursions yield the weight
$J_Q(t)=\int_0^1(1-\max\{t,Q(u)\})\,du$ for a trial path $Q$.
Its concavity lets us compare costs through their rates of decay
after $q$. At zero margin and critical load, the rate comparison
was proved in \cite[Theorem~19 and Appendix~F.5]{ZSRegular}.
Proposition~21 there uses common slopes to bound the performance
of regular algorithms. We extend the comparison to every real
margin and retain $\Delta$ below capacity.

In \eqref{eq:alltrials} the recursions give the two outer bounds.
The cost comparison gives the middle bound, which is sharp at
the minimizing constant path.

For general paths, \eqref{eq:gap-all} bounds the excess cost from
below by two nonnegative integrals and an endpoint term. The latter
is essential for the factor $1/(1-I)$ in \eqref{eq:profile-gap}.

To pass from pressure to counts, we also need the distance from
an approximate solution to its repair. Appendix~\ref{sec:repair}
extends the bounds of \cite[Section~3]{ZSRegular} to real target
levels. The resulting Hamming ball estimate \eqref{eq:hamming}
controls the entropy lost in repair.

\subsection{Relation to earlier results}

\paragraph{Counting entropy and frozen paths.}
Early calculations studied how the volume of admissible interactions
depends on the margin \cite{Gardner}. For binary couplings, an
extension of the analysis in \cite{GD} led to a frozen one-step
solution \cite[Eqs.~(17)--(20)]{KM}. Equation~\eqref{eq:frozen}
recovers the proposed rescaling. Theorem~\ref{th:paths} shows that
the resulting family exhausts the minimizers at capacity.

At small loads, the counting formula for half-spaces was announced
in \cite{TalHalf} and proved in \cite[Chapter~9]{TalCube}.
The small-load result extends to more general activation functions
\cite[Theorem~1.1]{BNSX}. At zero margin, the conditional moment
estimates in \cite[Theorem~1.4]{DS}, under the hypotheses stated
there, also yield the counting limit just below capacity.
Appendix~\ref{sec:local} gives the argument. Theorem~\ref{th:count}
covers the full interval $0<\alpha<a(k)$ at each real $k$.
The variables $(q,\psi)$ in the conditional moment calculation
correspond to $(q,u_q^2)$ here, where $u_q$ maximizes the spin
expression in \eqref{eq:BL}. The stronger conjecture in
\cite[Eq.~(1.12)]{DS} asks whether a stationary value of a
sample-dependent functional approximates the log count to within
a bounded error with high probability.

\paragraph{The capacity curve.}
Early two-sided bounds for random half-cubes
\cite{KR} and~\cite{Tal99} were followed by the zero-margin
upper bound $0.847$ \cite{AT}. The threshold is sharp for
Bernoulli disorder \cite{Xu}. A sharp threshold sequence
and universality hold for a class of constraints that includes
half-spaces \cite{NS}. At zero margin, the lower bound in
\cite{DS} and the upper bound in \cite{Huang} match under
numerical conditions. A computer-assisted verification for
Gaussian and fixed i.i.d.\ standardized subgaussian entries is
reported in \cite[Theorem~1.1 and Remark~1.2]{Shmalo}.

For every real margin, the Gaussian capacity upper bound in
\cite[Theorem~3.6]{Huang} requires Conditions~1.3, 3.1, 3.3
and~3.4 of that paper. For $-0.65\le k\le0.19$, the computation
in \cite[Theorem~3]{ShmaloMargin} certifies a fixed point in
specified parameter rectangles and a unique zero on the resulting
branch. A further check gives Gaussian upper bounds at
$k=-0.45,-0.05,0.05,0.0995,0.13$
\cite[Theorem~4]{ShmaloMargin}. For large negative margins the
leading-order bounds match, while for large positive margins an
asymptotically optimal algorithm is known
\cite[Theorems~2.4 and~3.13]{LSZ}. Theorem~\ref{th:storage}
identifies the threshold at each fixed margin. In the online
model, where each sign is fixed as soon as its column arrives,
the Gaussian threshold is known for every fixed real margin
\cite[Theorem~1.1]{JL}.

\paragraph{Scalar equations and variational formulas.}
The general-margin formula in \cite[Theorem~3]{Stojnic} assumes
second-level random duality. Appendix~\ref{sec:comparison}
relates the corresponding equations to ours and compares the
branch studied in \cite{FCB}. For $k\ge0$, the replica-symmetric
saddle is unique on a load interval extending beyond capacity
\cite{Nakajima}. Uniqueness of the scalar saddle leaves open the
comparison with nonconstant paths.

Gaussian pressure formulas are available for bounded Borel
potentials \cite{OAIIsing} and for Lipschitz potentials
\cite[Theorems~1.1, 1.7 and 1.8]{FuSohn}. The latter work also
gives entropy and capacity formulas for hard constraints defined
by closed sets containing a half-line. A Hamilton--Jacobi
equation determines the free energy for potentials represented
by a bounded auxiliary spin \cite[Eq.~(1.11) and Theorem~1.4]{CM}.
Upper bounds are also known for priors supported on a sphere,
including the discrete cube \cite[Theorem~2.1]{Camilli}.

Proposition~\ref{prop:full} evaluates the Gaussian infima for
hard constraints. The universality results in
\cite[Theorems~1.7 and~1.11]{NS} then transfer both limits to
fixed i.i.d.\ standardized subgaussian laws. For counting,
truncate the normalized log count from below
at a positive level below the Gaussian limit. With high probability
the truncated value exceeds this level, so the truncation is
inactive. Section~\ref{sec:feasibility} also allows laws varying
with the entry and dimension and proves \eqref{eq:exclusion}.

\subsection{Geometry and search below capacity}

\paragraph{Isolated solutions.}
Early work on clustering and freezing examined the entropy of
solution pairs at fixed Hamming distance \cite{HWK}. Computing
the entropy around a typical reference solution led to the
prediction that it is isolated \cite{HK}.

Assume a fixed i.i.d.\ law satisfying \eqref{eq:entries},
$M=\lfloor\alpha N\rfloor$ and $0<\alpha<\gamma_k$.
For $0<\delta<1$, let $I_N(\delta)$ count solutions at Hamming
distance greater than $\delta N$ from every other solution.
The strong freezing theorem \cite[Theorem~1.1]{GL} gives constants
$\delta,c>0$ such that
\[
 (1-e^{-c\sqrt N})\mathcal N_N(k)\le I_N(\delta)\le\mathcal N_N(k)
\]
with high probability. By Theorem~\ref{th:count},
$N^{-1}\log I_N(\delta)$ therefore converges in probability to
$\Sigma_k(\alpha)$. The parameter $q_\alpha(k)$ describes the
variational optimum. Determining the distribution of
$N^{-1}\sum_j s_j s'_j$ for two independent uniform solutions
$s,s'$ would require a separate argument.

\paragraph{Finding a solution.}
For Gaussian entries, consider an algorithm satisfying the
resampling stability condition in \cite[Theorems~1.1 and~1.4]{GHLS}.
Its probability of finding a solution counted by $I_N(\delta)$
stays bounded away from one. If the algorithm finds some solution
with high probability, its probability of finding such an isolated
solution tends to zero.

For Gaussian entries at $k=0$, the regular algorithmic capacity
$\alpha_{\rm reg}$ \cite{ZSRegular} is the threshold for search
with $o(N^2)$ adaptive exact scalar linear measurements
\cite[Theorem~1]{ZSQueries}. For
$\alpha_{\rm reg}<\alpha<a(0)$, exponentially many solutions exist
with high probability by Theorem~\ref{th:count}, yet finding one
with high probability requires $\Theta(N^2)$ measurements even
with unlimited computation.

In this interval, let $\Xi'$ be an independent copy of $\Xi$
and set $\rho_N=1-1/N$. A solver sees $\Xi$ and a predictor
sees $\rho_N\Xi+\sqrt{1-\rho_N^2}\,\Xi'$. For every sufficiently
small fixed $\epsilon>0$, the probability that the solver finds a
solution and the predictor recovers it within Hamming distance
$\epsilon N$ stays bounded away from one
\cite[Theorem~3 and Corollary~5]{ZSQueries}.

For Gaussian patterns, a companion manuscript in preparation
\cite{RelativeCapacity} studies how the fraction of storage capacity
attainable by regular algorithms varies with the margin.
Whether polynomial-time algorithms with full matrix access can
find a solution with high probability at every fixed subcritical
load remains open.
\section{The Ising pressure and constant paths}\label{sec:pressure}

A potential $f:\R\to\R$ assigns log weight $f(y)$ to a field of
value $y$. We use counting measure on the cube, so the pressure
\begin{equation}\label{eq:pressure}
 p_N(f)=\frac1N\log\sum_{s\in\{-1,1\}^N}
              \exp\left(\sum_{i=1}^M f((As)_i)\right)
\end{equation}
equals $\log 2$ at $f=0$. For bounded Lipschitz potentials, two Gaussian
recursions determine its limit. The row recursion accounts for
the constraints and the spin recursion for the choice of signs.

\subsection{Rank and variance}

We first work with \emph{finite paths}. Such a path takes values
$0\le q_0\le\cdots\le q_{m-1}<1$ on the successive intervals
$[\zeta_i,\zeta_{i+1})$ of a partition $0=\zeta_0<\cdots<\zeta_m=1$.
Set $q_{-1}=0$ and $q_m=1$. A path that reaches one before the
last rank falls outside this class, even if it has only one jump.

At each step the rank sets the slope of a Gaussian transform and
the increment in overlap sets its variance. For a Lipschitz
function $F:\R\to\R$, slope $\lambda\ge0$ and variance $d\ge0$ define
\[
 T_{\lambda,d}F(y)=
 \begin{cases}
 \lambda^{-1}\log\E\exp\{\lambda F(y+\sqrt d\,G)\},&\lambda>0,\\
 \E F(y+\sqrt d\,G),&\lambda=0 .
 \end{cases}
\]
These transforms preserve the Lipschitz bound. All expectations
are finite because $F$ grows at most linearly. The row value is
\begin{equation}\label{eq:row}
 V_f(Q)=(T_{\zeta_0,q_0-q_{-1}}\cdots
               T_{\zeta_m,q_m-q_{m-1}} f)(0).
\end{equation}
Read \eqref{eq:row} from right to left. The first transform uses
the remaining variance $1-q_{m-1}$ at slope one. The last takes
an ordinary expectation at slope zero.

The spin recursion uses an auxiliary variance profile $h$,
a nonnegative nondecreasing step function of rank. On a common
refinement of the partitions
of $Q$ and $h$, write $h_i$ for the value of $h$ on
$[\zeta_i,\zeta_{i+1})$ and put $h_{-1}=0$. Set $h_*=h_{m-1}$ and
$F_*(y)=\log(2\cosh y)-h_*/2$. Define
\begin{align}
 U_h&=(T_{\zeta_0,h_0-h_{-1}}\cdots
              T_{\zeta_{m-1},h_{m-1}-h_{m-2}} F_*)(0),\notag\\
 \mathcal S(Q)&=\sup_h\left\{U_h+\tfrac12\int_0^1h(u)Q(u)\,du\right\}.
 \label{eq:spin}
\end{align}
A transform of variance zero is the identity, so neither recursion
depends on the refinement. The supremum ranges over all partitions
for $h$. Since $U_h$ depends only on $h$, \eqref{eq:spin} defines
$\mathcal S(Q)$ for any overlap path. Taking $h=0$ gives
$\mathcal S(Q)\ge\log 2$.

\subsection{Gaussian pressure and entrywise replacement}

\begin{proposition}[Pressure at a fixed potential]\label{prop:pressure}
Suppose the entries are independent and satisfy \eqref{eq:entries}.
For each fixed bounded Lipschitz potential $f$,
\begin{equation}\label{eq:isingpressure}
 \lim_{N\to\infty}\E p_N(f)
 =\inf_{Q\ \mathrm{finite}}\{\mathcal S(Q)+\alpha V_f(Q)\}.
\end{equation}
The random pressure $p_N(f)$ converges in probability to the same limit.
\end{proposition}

\begin{proof}
For standard Gaussian entries and $M=\lfloor\alpha N\rfloor$,
\eqref{eq:isingpressure} follows from
\cite[Theorem~2.3, Corollary~3.3 and Lemma~8.1]{OAIIsing}. To see
why finite paths suffice, approximate any path from below by
step paths taking values strictly below one on $[0,1)$. This
can only decrease the spin cost, since each test field is
nonnegative. The row values converge by $L^1$ continuity
\cite[Lemma~8.1]{OAIIsing}. Section~\ref{sec:fullpaths} gives
the construction and identifies our functionals with those of
\cite[Theorem~1.1]{FuSohn}, which also gives the Gaussian result
for the Ising prior and a deterministic channel.

Two conventions account for the form of \eqref{eq:isingpressure}.
Equation~(2.1) of \cite{OAIIsing} lists variance first and uses
uniform probability on signs. Counting measure multiplies the
partition function by $2^N$, adding $\log 2$ to the pressure.
We absorb this constant into $\log(2\cosh y)$ because the transforms
commute with addition of constants. Each extra row changes the
pressure by at most $\|f\|_\infty/N$, so $M/N\to\alpha$ suffices.

To replace the Gaussian entries one at a time \cite{Chatt}, first
approximate $f$ uniformly by a smooth $F$ with bounded first three
derivatives. Write $\partial_{ij}$ for differentiation in the
unscaled entry $\Xi_{ij}$ and set
$D_\ell(s)=F^{(\ell)}((As)_i)(s_j/\sqrt N)^\ell$.
Write $\langle\cdot\rangle$ for expectation under the normalized
weights in \eqref{eq:pressure} with potential $F$. The third
derivative of $Np_N(F)$ is
\[
 \langle D_3\rangle+
 3\big(\langle D_1D_2\rangle-\langle D_1\rangle\langle D_2\rangle\big)
 +\langle(D_1-\langle D_1\rangle)^3\rangle .
\]
Each factor $D_\ell$ is $O_F(N^{-\ell/2})$, so
$|\partial_{ij}^3p_N(F)|\le C_F N^{-5/2}$ uniformly over the
matrix. Conditional on all other entries, expand at $\Xi_{ij}=0$.
Independence and matching first and second moments cancel the
terms through order two in expectation. The uniform bound on
third absolute moments makes the total remainder
$O_{F,K_0}(MN\,N^{-5/2})=o(1)$. Replacing $F$ by $f$ in either
pressure costs at most $(M/N)\|F-f\|_\infty$. Let $N\to\infty$
and then let the approximation error tend to zero.

Finally, changing a single row changes $p_N(f)$ by at most
$(\sup f-\inf f)/N$. The bounded differences inequality gives
concentration around the mean.
\end{proof}

\subsection{Averaging the spin profile on constant blocks}\label{sec:block}

Even when $Q$ is constant, \eqref{eq:spin} allows $h$ to vary.
We use the first variation in \cite[Lemma~3.1]{OAIIsing} to show
that averaging $h$ within each block cannot decrease the objective.
The argument covers a final block with $Q=1$, as needed at capacity.

\begin{lemma}[Block averages]\label{lem:block}
If $Q$ is a nondecreasing step path, the supremum in
\eqref{eq:spin} is unchanged by restricting $h$ to be constant
on each interval of constancy of $Q$.
\end{lemma}
\begin{proof}
On a common refinement, put $w_i=\zeta_{i+1}-\zeta_i$ and
$d_i=h_i-h_{i-1}$. Starting with $F_{m-1}(y)=\log(2\cosh y)$,
define $F_{i-1}=T_{\zeta_i,d_i}F_i$ for $i=m-1,\dots,0$.
Then $U_h=F_{-1}(0)-h_*/2$. To differentiate this recursion,
start at $Z_{-1}=0$. Given $Z_{i-1}$, draw $Z_i$ from
$N(Z_{i-1},d_i)$ with density reweighted by
$\exp\{\zeta_i F_i(Z_i)\}$ and normalized to mass one.
Thus $K_i F(y)=\E[F(Z_i)\mid Z_{i-1}=y]$ defines the
transition operator, with $Z_i=y$ when $d_i=0$.
Differentiating with respect to the starting point gives
\[
 F_{i-1}'=K_i F_i',\qquad
 F_{i-1}''=K_i F_i''+\zeta_i\{K_i[(F_i')^2]-(F_{i-1}')^2\}.
\]
Conditional Jensen's inequality makes
$\rho_i=\E[F_i'(Z_i)^2]$ nondecreasing for $-1\le i<m$.
Differentiating with respect to variance gives
\[
 2\partial_{d_i}F_{-1}(0)=\E F_i''(Z_i)+\zeta_i\rho_i .
\]
Indeed, the heat equation gives half the conditional mean of
$F_i''+\zeta_i(F_i')^2$ at step $i$. Each earlier step propagates
this derivative by its kernel. At zero slope the same calculation
uses the ordinary heat equation. At zero variance the derivatives
are from the right. The first spatial derivatives are bounded by
one, and the recursion bounds the second derivatives. Gaussian
domination thus gives continuity when levels coincide.

For $i<m-1$, increasing $h_i$ increases $d_i$ and decreases
$d_{i+1}$ by the same amount. The recursion for $F_i''$ gives
$\E F_i''(Z_i)-\E F_{i+1}''(Z_{i+1})
=\zeta_{i+1}(\rho_{i+1}-\rho_i)$.
Subtracting the two variance derivatives leaves
$2\partial_{h_i}U_h=-w_i\rho_i$ for distinct levels. For the last
level, use $F_{m-1}''=1-(F_{m-1}')^2$ and differentiate $-h_*/2$.
Along any line of admissible profiles this gives
\begin{equation}\label{eq:fieldvariation}
 2\,\frac{d}{ds}U_{h(s)}=-\sum_{i=0}^{m-1} w_i \dot h_i(s)\rho_i(s).
\end{equation}
Replace $h$ on each constant block of $Q$ by its average $\bar h$.
This preserves monotonicity and $\int hQ$. Along
$h(s)=\bar h+s(h-\bar h)$, the sequences $h_i-\bar h_i$ and
$\rho_i(s)$ are both nondecreasing within each block. The first
has weighted mean zero, so their weighted product sum is
nonnegative. Equation~\eqref{eq:fieldvariation} now gives
$U_{\bar h}\ge U_h$.
\end{proof}

\subsection{Evaluation at a constant path}

For a constant path $Q\equiv p<1$, abbreviated to $p$,
Lemma~\ref{lem:block} lets us take $h\equiv u^2$ with $u\ge0$.
To find the maximizer $u_p$ in \eqref{eq:BL}, differentiate in
$u$ and integrate by parts against the Gaussian law. This gives
\[
 \E[G\tanh(uG)]-(1-p)u
    =u\big(\E\sech^2(uG)-(1-p)\big).
\]
As $u$ increases from zero to infinity, $\E\sech^2(uG)$ decreases
strictly from one to zero. Thus the unique maximizer satisfies
\begin{equation}\label{eq:inner}
 \E\tanh^2(u_pG)=p,\qquad u_0=0.
\end{equation}

\begin{lemma}[Constant trials]\label{lem:constant}
For $0\le p<1$, $\mathcal S(p)=B(p)$. For every Lipschitz
potential $f$ and independent standard normals $G,G'$,
\begin{equation}\label{eq:constant}
 V_f(p)=\E_G\log\E_{G'}\exp f(\sqrt p\,G+\sqrt{1-p}\,G').
\end{equation}
For $k\in\R$, penalty strength $\beta>0$ and either of the
two potentials
\begin{equation}\label{eq:potentials}
 f_{\beta,k}(y)=-\beta\min\{1,(k-y)_+\},\qquad
 \widetilde f_{\beta,k}(y)=-\beta(k-y)_+,
\end{equation}
the row value decreases to $-L_k(p)$ as $\beta\to\infty$.
\end{lemma}

\begin{proof}
Substituting $h\equiv u^2$ into \eqref{eq:spin} gives the supremum
in \eqref{eq:BL}. In \eqref{eq:row} only two transforms remain,
with slopes zero and one, giving \eqref{eq:constant}.

For either potential, the exponential decreases to the half-line
indicator. Conditional on $G$, the limiting probability is positive
since $p<1$. Apply dominated convergence to the inner expectation
and monotone convergence to its negative logarithm.
\end{proof}

The two penalties have different roles. The bounded $f_{\beta,k}$
allows entrywise replacement in Proposition~\ref{prop:pressure}.
The unbounded $\widetilde f_{\beta,k}$ defines the hard constraint
in the full path formula of \cite{FuSohn}.
\section{A scalar stationary point and two martingales}\label{sec:scalar}

We first exclude both endpoints of the scalar optimization.
An interior stationary point then specifies two martingales and a
joining time $q$. The costs up to $q$ will agree. The difference
between the remaining costs will distinguish subcritical loads
from the critical load.

\subsection{Why the minima are interior}

For $0\le t<1$, let $P_t(y)$ be the probability that a Brownian
motion at $y$ at time $t$ ends in $[k,\infty)$ at time one. Set
\[
 P_t(y)=\Phi\left(\frac{y-k}{\sqrt{1-t}}\right),\qquad
 g_t(y)=\partial_y\log P_t(y),\qquad C_k=\E(k-G)_+^2 .
\]
Here $C_k$ is the expected squared deficit for one Gaussian
field. Write $\psi(q)=u_q^2$, where $u_q$ solves \eqref{eq:inner}.
For $0\le q<1$,
\begin{equation}\label{eq:scalar-derivatives}
 2B'(q)=\psi(q),\qquad
 2L_k'(q)=\E g_q(\sqrt q\,G)^2 .
\end{equation}
At zero we take right derivatives. For the first identity,
bound the difference quotient for $B$ by testing each of two
nearby objectives at the other's maximizer. The bounds agree
in the limit by continuity of $u_q$ in \eqref{eq:inner}.
For the second identity, the backward heat equation for $P$ gives
$(\partial_t+\tfrac12\partial_{yy})(-\log P_t)=g_t^2/2$.
Apply It\^o's formula along Brownian motion and take expectations.
The Gaussian tail bound $\varphi(y)/\Phi(y)\le C(1+|y|)$ ensures
polynomial growth in $y$ on compact time intervals below one.

\begin{lemma}[Interior minima]\label{lem:interior}
The ratio in \eqref{eq:gamma} attains its minimum in $(0,1)$ and
\begin{equation}\label{eq:boundary}
 0<\gamma_k<\min\left\{\frac{\log 2}{-\log\Phi(-k)},
                           \frac{2}{\pi C_k}\right\}.
\end{equation}
The map $k\mapsto\gamma_k$ is continuous. For $0<\tau\le\gamma_k$
the function $B-\tau L_k$ also has an interior minimum. Its value
is continuous in $(\tau,k)$ on this domain, positive for
$\tau<\gamma_k$ and zero for $\tau=\gamma_k$.
\end{lemma}

\begin{proof}
By \eqref{eq:scalar-derivatives}, both $B/L_k$ and $B-\tau L_k$
have strictly negative right derivative at zero. To examine
$q\uparrow1$, put $R=1-q$. Uniformly for $k$ in a compact interval,
\begin{align}
 B(q)&=\frac1{\pi R}+O(1),\notag\\
 L_k(q)&=\frac{C_k}{2R}+\frac{\Phi(k)}2\log(1/R)+O(1).
 \label{eq:expansion}
\end{align}
For the first expansion, replacing $\log(2\cosh y)$ by $|y|$
costs at most $\log 2$. The resulting quadratic in $u$ has
maximum $1/(\pi R)$. For the second, use
$-\log\Phi(-z)=z^2/2+\log(1+z)+O(1)$ for $z\ge0$ and
$-\log\Phi(-z)\le\log 2$ for $z<0$. On $\sqrt q\,G<k$ the
logarithmic term is
\[
 \tfrac12\log(1/R)+\log(\sqrt R+|k-\sqrt q\,G|).
\]
The second term has uniformly bounded absolute first moment.
For $q\ge1/2$, the bounded density of $k-\sqrt q\,G$ controls the
logarithmic singularity and its first moment controls the positive
part. By Cauchy--Schwarz, replacing $\sqrt q\,G$ by $G$ changes the
expected squared deficit by $O(R)$. The normal distribution
function gives the same error for the probability of a deficit.

Dividing the expansions yields
\[
 \frac{B(q)}{L_k(q)}=\frac{2}{\pi C_k}
 \left(1-\frac{\Phi(k)}{C_k}R\log(1/R)+O(R)\right).
\]
On compact sets of margins, $C_k$ and $\Phi(k)$ are bounded
away from zero. The logarithmic correction therefore makes the
ratio approach its limit from below, even when $k<0$.
Together with the derivative at zero, this excludes both
endpoints. The uniform expansions give a jointly continuous
extension of the ratio to $[0,1]\times\R$, so compactness gives
continuity of $\gamma_k$.

For $\tau<2/(\pi C_k)$, the difference $B-\tau L_k$ tends to
$+\infty$ as $q\uparrow1$, locally uniformly in $(\tau,k)$.
By \eqref{eq:boundary} this covers the entire stated domain.
We may therefore minimize over a common compact interval locally,
which proves continuity of the minimum. Its sign follows from
$B\ge\gamma_k L_k$ and $L_k(q)\ge L_k(0)>0$, with equality in
the first bound at a minimizer of the ratio.
\end{proof}

For Gaussian entries, $q=0$ gives the first-moment bound. As
$q\uparrow1$ we recover the Gaussian comparison bound in
\cite[Theorem~6 and Eq.~(48)]{Stojnic13}, where
$f_{\rm gar}(k)=\E(G+k)_+^2=C_k$.

\subsection{Stationarity and the two cost rates}

Fix $q\in(0,1)$ and $\tau>0$, put $R=1-q$, $\psi=\psi(q)$, and assume
\begin{equation}\label{eq:join}
 \psi=\tau\E g_q(\sqrt q\,G)^2,\qquad
 \Delta=2\{B(q)-\tau L_k(q)\}\ge0 .
\end{equation}
An interior stationary point of $B/L_k$ satisfies \eqref{eq:join}
with $\tau=B(q)/L_k(q)$ and $\Delta=0$. For $0<\tau\le\gamma_k$,
any minimizer of $B-\tau L_k$ satisfies the same equations, now
with $\Delta$ twice the minimum value. We construct the processes
for any such point. Uniqueness will follow from the comparison
in Section~\ref{sec:unique}.

Let $W$ and $Z$ be standard Brownian motions on separate spaces
with their augmented natural filtrations $\mathcal F_t^W$ and
$\mathcal F_t^Z$. Time $t\in[0,1]$ indexes variance. We seek a
spin martingale $X$ and a row martingale $Y$ with deterministic
initial row mean $x\in\R$ and square-integrable adapted
integrands $w_t$ and $v_t$. We define their cost rates $c$ and
$b$ alongside the dynamics
\begin{equation}\label{eq:process}
 \begin{aligned}
 X_0&=0,& dX_t&=w_t\,dW_t,& c(t)&=(\E w_t)^2,\\
 Y_0&=x,& dY_t&=(1+v_t)\,dZ_t,& b(t)&=\tau\E v_t^2 .
 \end{aligned}
\end{equation}
The spin clock is chosen so that $\E w_t^2=1$ almost everywhere.
Thus $t=\E X_t^2$, whereas $c(t)$ uses the square of the
\emph{mean} of $w_t$. On the row side, $v_t$ measures the change
from the unit diffusion coefficient of $Z$. We adapt the construction
in \cite[Appendices~F.2--F.3]{ZSRegular} by conditioning the row at
level $k$ and retaining $\Delta$.

\subsection{The spin martingale}\label{sec:spin-process}

Let $\mathcal B$ be a Brownian motion. On the first interval
$0\le s\le\psi$, define
\[
 M_s=\E[\tanh\mathcal B_\psi\mid\mathcal B_s],\qquad
 \sigma_s=\E[\sech^2\mathcal B_\psi\mid\mathcal B_s].
\]
Differentiating the heat extension gives $dM_s=\sigma_s\,d\mathcal B_s$.
Set $t=\E M_s^2$ and $X_t=M_s$. By \eqref{eq:inner} the clock
runs from zero to $q$, and It\^o isometry gives
$dt/ds=\E\sigma_s^2>0$. Hence $w_t=\sigma_s/\sqrt{\E\sigma_s^2}$.
The map from $\mathcal B_s$ to $M_s$ is strictly increasing, so $w_t$
is a nonnegative function of $(t,X_t)$. Since $\sigma$ is a
martingale of mean $R$, its second moment is nondecreasing. Hence
\begin{equation}\label{eq:spin-prefix}
 c(t)=R^2/\E\sigma_s^2\ \text{is nonincreasing on }[0,q],
 \qquad \int_0^q c(t)\,dt=\psi R^2.
\end{equation}

For the second interval, take an independent Brownian motion
$\mathcal B'$ and solve
\begin{equation}\label{eq:flow}
 dD_z=d\mathcal B'_z+\tanh D_z\,dz,\qquad
 D_0=\mathcal B_\psi,\qquad X_t=\tanh D_z,\qquad \ell=1-X_t^2 .
\end{equation}
It\^o's formula gives $d(\tanh D_z)=\ell\,d\mathcal B'_z$.
Use the clock $t=\E[\tanh^2 D_z]$, starting at $q$. Then
\[
 1-t=\E\ell,\qquad dt/dz=\E\ell^2\ge(1-t)^2,\qquad
 w_t=\frac{\ell}{\sqrt{\E\ell^2}},\qquad
 c(t)=\frac{(\E\ell)^2}{\E\ell^2}.
\]
The differential inequality forces $t\to1$ as $z\to\infty$.
At the join, $\sigma_\psi=\sech^2\mathcal B_\psi$, so the two formulas
for $w_q$ agree. On each interval, integrating the square root of
the deterministic clock derivative against the original Brownian
motion gives a Brownian motion in time $t$. Concatenating the
increments gives $W$ in \eqref{eq:process}.

Bounded martingale convergence yields $X_1$ with $\E X_1=0$ and
$\E X_1^2=1$. Since $|X_1|\le1$, it takes the two signs with
equal probability.

\subsection{Conditioning a row after the joining time}\label{sec:row-process}

Fix $H=Z_q$ and condition only the subsequent path. As in the
entropy-minimizing bridge construction \cite[Section~2.5, Lemma~10]{Lehec},
the change of measure depends only on the endpoint.
Starting at $S_q=H$, solve
\begin{equation}\label{eq:conditioned}
 dS_t=dZ_t+g_t(S_t)\,dt,\qquad q\le t<1.
\end{equation}
For fixed $H$, the law of $S$ is that of Brownian motion started
at $H$ at time $q$ and conditioned to end in $[k,\infty)$.
To see this, let $\widetilde Z$ be an unconditioned Brownian
motion started at $H$ at time $q$. The likelihood ratio through
time $t$ is $P_t(\widetilde Z_t)/P_q(H)$. The backward heat
equation gives $g_t(\widetilde Z_t)$ as the integrand in its
stochastic logarithm.
The change of measure thus gives the drift in \eqref{eq:conditioned}.
To bound its spatial derivative, use the identities
\begin{equation}\label{eq:trunc}
 \sqrt{1-t}\,g_t(y)=m,\qquad
 (1-t)\partial_y g_t(y)=d-1 .
\end{equation}
Here $m$ and $d$ are the mean and variance of a standard normal
conditioned to exceed $(k-y)/\sqrt{1-t}$. Integrating the density
and its first two moments over this half-line gives both identities
and $0<d<1$. The drift is therefore Lipschitz in space on every
time interval bounded away from one. The conditioned path extends
continuously to time one. Averaging its endpoint law over the
original Gaussian $H$ gives the mixture in \eqref{eq:field-laws},
\begin{equation}\label{eq:mixture}
 \pi_{k,q}=\int_\R\law(h+\sqrt R\,G'\mid h+\sqrt R\,G'\ge k)
                    \,N(0,q)(dh),
\end{equation}
with $R=1-q$. The conditional second moment of $S_1$ satisfies
\[
 \E[S_1^2\mid H]=H^2+R+R(H+k)g_q(H)\le C_{k,q}(1+H^2).
\]

We can therefore define the square-integrable martingale
$Y_t=\E[S_1\mid\mathcal F_t^Z]$. For $q\le t<1$, the conditional
normal mean is $Y_t=S_t+(1-t)g_t(S_t)$. Differentiating the
equation for $\log P$ and applying It\^o's formula gives
$dg_t(S_t)=\partial_y g_t(S_t)\,dZ_t$. For $t<q$, conditioning
first at $q$ gives $Y_t=Z_t+R\E[g_q(H)\mid Z_t]$. Consequently
\begin{equation}\label{eq:v}
 x=R\E g_q(H),\qquad
 v_t=\begin{cases}
 R\E[\partial_y g_q(H)\mid Z_t],&0\le t\le q,\\
 (1-t)\partial_y g_t(S_t),&q<t<1 .
 \end{cases}
\end{equation}
The two formulas agree at $q$, and \eqref{eq:trunc} gives
$-1\le v_t\le0$. On $[0,q]$, $v_t$ is a martingale, so $b$ is
nondecreasing. Applying It\^o isometry to $Y_q-Z_q$ and then
using \eqref{eq:join} and \eqref{eq:spin-prefix} gives
\begin{equation}\label{eq:prefix}
 \tau x^2+\int_0^q b(t)\,dt
 =\tau R^2\E g_q(H)^2=\psi R^2=\int_0^q c(t)\,dt .
\end{equation}

\subsection{Remaining entropies}\label{sec:entropies}

For $q\le t<1$, let $U(t)$ and $V(t)$ denote the remaining
weighted costs of the spin and row martingales, respectively,
\[
 U(t)=\int_t^1\frac{c(s)}{1-s}\,ds,\qquad
 V(t)=\int_t^1\frac{b(s)}{1-s}\,ds .
\]
Write $H_{\rm b}(p)=-p\log p-(1-p)\log(1-p)$ for binary entropy,
with $0\log0=0$, and set $\mathcal H(y)=2H_{\rm b}((1+y)/2)$.
These costs have the entropy representations
\begin{align}
 U(t)&=\E\mathcal H(X_t),\notag\\
 V(t)&=\tau\E\big[-2\log P_t(S_t)-(1-t)g_t(S_t)^2\big].
 \label{eq:remaining}
\end{align}

For the spin identity, apply It\^o's formula to
$\mathcal H((1-\epsilon)X_s)$ from $t$ to one, using
$\mathcal H''(y)=-2/(1-y^2)$. As $\epsilon\downarrow0$, bounded
convergence applies to the entropy and monotone convergence to
the magnitude of the curvature term. The terminal entropy is zero
because $X_1$ is a sign. The drift contributes the stated integral
since $\E[w_s^2/(1-X_s^2)]=\E\ell/\E\ell^2=c(s)/(1-s)$.

For the row identity, set $\mathcal I(t)=\E g_t(S_t)^2$. Applying It\^o's
formula to $\log P_t(S_t)$ along \eqref{eq:conditioned} gives
\[
 \int_t^1 \mathcal I(s)\,ds=-2\E\log P_t(S_t).
\]
To justify the upper endpoint, first stop at $T<1$. Conditional
on $H$, the mean of $-\log P_T(S_T)$ equals the unconditioned
mean of $-P_T(\widetilde Z_T)\log P_T(\widetilde Z_T)$ divided by $P_q(H)$. The
numerator tends to zero by bounded convergence. Concavity of
$-p\log p$ bounds the quotient by $-\log P_q(H)$, which is
integrable over $H$. This proves the identity and the integrability
of $\mathcal I$ up to one.

The martingale differential for $g_s(S_s)$ gives
$\mathcal I'(s)=\E(\partial_y g_s(S_s))^2$. Thus $\mathcal I$ is nondecreasing and
$(1-T)\mathcal I(T)\to0$. By \eqref{eq:v}, the integrand defining $V$
is $\tau(1-s)\mathcal I'(s)$. Integration by parts now gives
\eqref{eq:remaining}.

At $t=q$, use $\mathcal H(\tanh y)=2\log(2\cosh y)-2y\tanh y$
and $\E[\mathcal B_\psi\tanh\mathcal B_\psi]=\psi R$ to obtain
\begin{equation}\label{eq:surplus}
 U(q)=2B(q)-\psi R,\qquad V(q)=2\tau L_k(q)-\psi R,\qquad
 U(q)-V(q)=\Delta .
\end{equation}
The common correction $\psi R$ cancels, leaving twice the scalar
objective as the difference in remaining costs.
\section{Entropy rates and concave weights}\label{sec:rates}

After time $q$ we compare the rates at which $U$ and $V$ decay.
The two estimates from \cite[Appendix~F.4]{ZSRegular} apply at
every margin. The spin estimate holds for all $\psi>0$, and the
row estimate holds at each truncation level. The strict separation
between the rates lets us retain the initial difference
\eqref{eq:surplus} under the weights used in Section~\ref{sec:paths}.

\subsection{Binary entropy along the spin process}

\begin{lemma}\label{lem:spin-rate}
For $q\le t<1$ the process \eqref{eq:flow} satisfies
$U(t)\le(2\log 2)c(t)$.
\end{lemma}

\begin{proof}
Reweight the law of $D_z$ by $\ell=\sech^2 D_z$ and normalize it
to obtain a probability measure $\nu$. We first show that, relative
to $\mu(dy)=\sech(y)\,dy/\pi$, its density is proportional to an
even function $a(y)$ that is nonincreasing in $|y|$.
For $z>0$ the transition density from $x$ to $y$ is
\[
 (2\pi z)^{-1/2}e^{-(y-x)^2/(2z)}\,e^{-z/2}\cosh(y)/\cosh(x).
\]
Indeed, the martingale $e^{-z/2}\cosh(x+\mathcal B'_z)/\cosh(x)$
tilts Brownian motion to give the drift in \eqref{eq:flow}.
Averaging the density over the initial $N(0,\psi)$ law and
reweighting by $\ell$ shows that $a$ is the convolution of
$e^{-x^2/(2\psi)}\sech x$ with a Gaussian of variance $z$.
At $z=0$ we take the initial function itself. Its superlevel sets
are centered intervals, and the Gaussian mass of each interval
decreases with the absolute shift. Integrating over the levels
proves the claimed monotonicity.

Put $s=\tanh^2 y$ and $F(s)=\mathcal H(\sqrt s)/(1-s)$.
We will compare the two measures using the increasing function
$(F(s)-F(0))/s$, extended by continuity at $s=0$.
For this, integrate the power series for
$\mathcal H'(y)=-2\operatorname{arctanh}y$ to obtain
\[
 \mathcal H(\sqrt s)=2\log 2-\sum_{j\ge1}\frac{s^j}{j(2j-1)} .
\]
By continuity at one, the coefficients in the sum add to $2\log 2$.
After division by $1-s$, the coefficient of $s^j$ in $F$ is
the sum of the positive terms beyond index $j$. This proves
monotonicity of the quotient.

We abbreviate $\int F(\tanh^2 y)\,\mu(dy)$ by $\mu(F)$ and
$\int\tanh^2 y\,\mu(dy)$ by $\mu(s)$, with the same convention
for $\nu$. The substitution $x=\tanh y$ gives $\mu(s)=1/2$.
Two integrations by parts give $\mu(F)=2$, since
\[
 \pi\mu(F)=\int_\R\cosh y\,\mathcal H(\tanh y)\,dy
 =\int_\R 2y\tanh y\,\sech y\,dy=2\pi .
\]
The boundary terms vanish since
$\mathcal H(\tanh y)=O((1+|y|)e^{-2|y|})$.
Under the probability measure proportional to $s\,d\mu$, the
functions $a$ and $(F-F(0))/s$ have opposite monotonicity in
$|y|$. Their covariance is therefore nonpositive, which yields
\[
 \frac{\nu(F)-F(0)}{\nu(s)}
 \le \frac{\mu(F)-F(0)}{\mu(s)}=4-4\log 2 .
\]
By the definition of the tilted law,
$\nu(F)=U/\E\ell$ and $1-\nu(s)=\E\ell^2/\E\ell$.
Setting $p=\nu(s)$ now gives
\[
 \frac{U}{c}=(1-p)\nu(F)
 \le(1-p)\{2\log 2+(4-4\log 2)p\}\le 2\log 2,
\]
where the last quadratic is decreasing for $p\ge0$ because
$\log 2>2/3$.
\end{proof}

\subsection{A normal variable conditioned on a half-line}

\begin{lemma}\label{lem:row-rate}
Condition a standard normal on a half-line of probability
$P\in(0,1)$. If $m$ and $d$ are its conditional mean and variance, then
\begin{equation}\label{eq:trunc-rate}
 (1-d)^2\le \tfrac23(-2\log P-m^2).
\end{equation}
Consequently $0<b(t)\le\tfrac23 V(t)$ for $q\le t<1$.
\end{lemma}

\begin{proof}
By reflection we may take the half-line to be $[-y,\infty)$.
Regard the following quantities as functions of $y$ and write
\[
 P=\Phi(y),\qquad m=\varphi(y)/P,\qquad u=y+m,\qquad
 \omega=1-d=mu,\qquad K=-2\log P-m^2 .
\]
The quantities $u$ and $d$ are the mean and variance of a $N(y,1)$
variable conditioned to be positive. In particular $0<\omega<1$.
Differentiating in $y$ gives
\[
 m'=-mu,\qquad u'=d,\qquad d'=m(u^2-d).
\]
The conditional survival function is
$F(s)=\Phi(y-s)/\Phi(y)$ for $s\ge0$. Its hazard rate
$-F'(s)/F(s)=m(y-s)$ is strictly increasing in $s$ since
$m'(y)<0$ for every $y$. Integrating the hazard
over two intervals of equal length, starting at $s$ and at zero,
gives $F(s+t)<F(s)F(t)$ for $s,t>0$. Integration over $s,t$ gives
\[
 (u^2+d)/2=\int_0^\infty sF(s)\,ds
 <\left(\int_0^\infty F(s)\,ds\right)^2=u^2.
\]
Thus $u^2>d$ and $d'>0$. To compare $\omega^2$ with $K$, consider
\[
 T=\frac{u d'}{d}=\omega\left(\frac{u^2}{d}-1\right).
\]
We first check that $T\to0$ as $y\to-\infty$. For $b_0=-y>0$,
the conditional law of $b_0(G-b_0)$ given $G>b_0$ has density
proportional to $\exp(-x-x^2/(2b_0^2))$ on $x>0$.
Dominated convergence for the first two moments gives
$b_0 u\to1$ and $b_0^2d\to1$, as required.

Since $d$ is strictly increasing, we may use $\log d$ as a
variable. Substituting $\frac{d}{d\log d}\log(u^2/d)=2d/T-1$ yields
\[
 \frac{dT}{d\log d}=(\omega+T)(2d/T-1)-\frac{d\cdot T}{\omega}.
\]
At $T=2/3$ the right side is
$2-3\omega^2-2/(3\omega)\le2-\sqrt[3]{9}<0$ by minimizing
$3\omega^2+2/(3\omega)$ over $\omega>0$. Thus $T$ cannot cross
$2/3$ from below. Now $K'=-2md<0$ and $(\omega^2)'=T K'$.
Both $K$ and $\omega^2$ vanish at $+\infty$, so integration gives
\[
 \omega(y)^2=\int_y^\infty T(s)(-K'(s))\,ds\le\tfrac23 K(y).
\]
Apply this inequality at $y=(S_t-k)/\sqrt{1-t}$, take expectations
and multiply by $\tau$. Equations~\eqref{eq:trunc}, \eqref{eq:v}
and \eqref{eq:remaining} give the claimed bound on $b(t)$.
\end{proof}

\subsection{Comparing the costs for every concave weight}

Before $q$ we can compare $c$ and $b$ pointwise. After $q$ it
suffices to compare their cumulative costs. Concavity of the
weight turns this integrated estimate into the bound we need.

\begin{lemma}[One pair for every concave weight]\label{lem:weighted-pair}
Fix $k,q,\tau$ satisfying \eqref{eq:join}. The martingales in
\eqref{eq:process} are adapted to their Brownian drivers.
The spin process satisfies $X_t\in[-1,1]$, $\E X_t^2=t$ and
$w_t=w(t,X_t)$ for a nonnegative measurable function $w$,
with $\E w_t^2=1$ almost everywhere.
Its terminal value $X_1$ is a fair sign. The row process satisfies
$Y_0=x$ and $Y_1\sim\pi_{k,q}$, with $v$ given by \eqref{eq:v}.
Let $b,c$ be as in \eqref{eq:process}. For every positive,
nonincreasing, concave polygonal function $J$ on $[0,1]$, this
same pair satisfies
\begin{equation}\label{eq:weighted}
 \int_0^1\frac{c(t)}{J(t)}\,dt\ \ge\
 \tau\left(\frac{x^2}{J(0)}+
       \int_0^1\frac{\E v_t^2}{J(t)}\,dt\right).
\end{equation}
The inequality also holds for nonincreasing concave polygonal
$J$ positive on $[0,1)$ and equal to $1-t$ near one. In this
case the left side minus the right side is at least $\Delta$.
For $J_p(t)=\min\{1-p,1-t\}$, $0\le p<1$, the difference between
the two sides is $\Delta$ if $p=q$ and strictly larger otherwise.
\end{lemma}

\begin{proof}
Section~\ref{sec:scalar} gives the stated process properties.
In particular, the deterministic time changes are invertible on
each open interval, so the new Brownian driver determines the
original Brownian increments there.

Put $\rho=1/(2\log 2)$ and $\eta_0=2/3$. The preceding lemmas
give $c\ge\rho U$ and $b\le\eta_0 V$ on $[q,1)$. Since
$\log 2<3/4$, we have $\rho>\eta_0$. At time $q$,
\eqref{eq:surplus} gives
\[
 c(q)\ge\rho U(q)\ge\rho V(q)>\eta_0 V(q)\ge b(q).
\]
On $[0,q]$, $c$ is nonincreasing and $b$ is nondecreasing.
Thus $c-b>0$ on this interval. Subtracting the initial row cost
by means of \eqref{eq:prefix} gives
\begin{equation}\label{eq:prefix-gap}
 \int_0^q\frac{c-b}{J}\,dt-\frac{\tau x^2}{J(0)}
 =\int_0^q(c-b)\left(\frac1{J(t)}-\frac1{J(0)}\right)dt\ge0.
\end{equation}

For $q<t<1$, set $z=(1-t)/R$. We have $U'=-c/(1-t)$ and
$V'=-b/(1-t)$. Integrating the bounds on their logarithmic
derivatives yields
\[
 U(t)\le U(q)z^\rho,\qquad V(t)\ge V(q)z^{\eta_0}.
\]
The cumulative difference therefore satisfies
\begin{align}
 D(t)&=\int_q^t\frac{c(s)-b(s)}{1-s}\,ds
       =\Delta-U(t)+V(t)\notag\\
 &\ge\Delta(1-z^\rho)+V(q)(z^{\eta_0}-z^\rho)>0
 \label{eq:cumulative}
\end{align}
for $q<t<1$. By \eqref{eq:remaining}, $D$ extends continuously
to $D(q)=0$ and $D(1)=\Delta$. The term involving $V(q)$
preserves strict positivity in the interior even when $\Delta=0$.

Concavity makes $\chi(t)=(1-t)/J(t)$ nonincreasing. Indeed, the
chord from $(s,J(s))$ to $(1,J(1))$ gives
$J(t)\ge J(s)(1-t)/(1-s)$ for $s<t<1$. Denote the left limit
at one by $\chi(1-)$ and the positive Stieltjes measure of
$-\chi$ by $-d\chi$. Its mass on $(s,t]$ is $\chi(s)-\chi(t)$.
Integration by parts gives
\begin{equation}\label{eq:suffix-gap}
 \int_q^1\frac{c-b}{J}\,dt
 = \chi(1-)\Delta+\int_{(q,1)}D(t)\,(-d\chi(t)).
\end{equation}
For a weight positive at one, $\chi(1-)=0$. For a weight that
vanishes there, first integrate on $[q,T]$ with $T<1$ and weight
$J+\epsilon$. Let $\epsilon\downarrow0$ and then $T\uparrow1$.
Both $c/J$ and $b/J$ are integrable by \eqref{eq:remaining}.
Since $\chi$ is one near the endpoint, the boundary product tends
to $\Delta$. Together with \eqref{eq:prefix-gap}, this proves
\eqref{eq:weighted} with the stated lower bounds on the difference.

For $J_p$ with $p<q$, the integrand in \eqref{eq:prefix-gap} is
strictly positive on $(p,q)$. For $p>q$, $\chi$ decreases strictly
on $(q,p)$, so \eqref{eq:suffix-gap} exceeds $\Delta$.
At $p=q$, $J_p$ is constant before $q$ and $\chi$ is constant after
$q$, leaving only the boundary term.
\end{proof}
\section{Comparison with all overlap paths}\label{sec:paths}

We now connect the weighted comparison to the Gaussian recursions.
For a finite path $Q$, choose the rank $u$ uniformly on $[0,1]$.
Let $\lambda$ be the distribution function of $Q(u)$ and set
\begin{equation}\label{eq:J}
 \lambda(t)=|\{u:Q(u)\le t\}|,\qquad
 J_Q(t)=\int_t^1\lambda(s)\,ds
       =\int_0^1(1-\max\{t,Q(u)\})\,du .
\end{equation}
Here $|\cdot|$ denotes Lebesgue measure. On each interval
$(q_{i-1},q_i)$, including the last, $\lambda$ equals the
recursion slope $\zeta_i$. Thus $J_Q$ is concave, nonincreasing,
positive on $[0,1)$ and equal to $1-t$ near one.
Our task is to show that the row and spin recursions both produce
this weight, so that Lemma~\ref{lem:weighted-pair} applies.

\subsection{A control representation}

Fix a horizon $T>0$, a deterministic step function
$\lambda:[0,T]\to[0,1]$ and an $L$-Lipschitz payoff
$f:\R\to\R$. Define $\mathcal T_{\lambda,T}f$
by composing the Gaussian transforms backwards from $f$ and
evaluating at zero. On each interval use slope $\lambda$ and
variance equal to the interval length. For a Brownian motion $Z$,
\begin{equation}\label{eq:control}
 \mathcal T_{\lambda,T} f
 =\sup_u \E\left[
 f\left(Z_T+\int_0^T\lambda(t)u_t\,dt\right)
  -\frac12\int_0^T\lambda(t)u_t^2\,dt\right].
\end{equation}
The controls $u_t$ are progressively measurable in the
filtration of $Z$ and satisfy $\E\int_0^T\lambda(t)u_t^2\,dt<\infty$. For $T=1$, $\lambda\equiv1$
and bounded $f$, this is the endpoint case of the variational
formula in \cite{BD}. For the Parisi equation with log-cosh
terminal data, see \cite[Theorem~3]{AC}. We give the proof for
step coefficients following \cite{JT,FuSohn}.

First take smooth Lipschitz data with bounded second derivative.
Let $F(t,y)$ be the value obtained by applying the transforms
on $[t,T]$ at initial state $y$, so $F(T,y)=f(y)$. The heat
equation on each interval of constant slope gives
$2F_t+F_{yy}+\lambda F_y^2=0$ and $|F_y|\le L$, with subscripts
denoting partial derivatives. For a control $u$, take $R_0=0$
and $dR_t=dZ_t+\lambda(t)u_t\,dt$. By It\^o's formula, the
initial value exceeds the payoff of $u$ by exactly
$\frac12\E\int_0^T\lambda(t)(u_t-F_y(t,R_t))^2\,dt$.
The feedback $u_t=F_y(t,R_t)$ attains equality. It is Lipschitz
in the state because differentiating a transform twice increases
the second derivative bound by at most $\lambda L^2$ per interval.

Both sides of \eqref{eq:control} change by at most the uniform
change in the terminal function. Smooth approximation therefore
extends the identity to Lipschitz data. Linear growth suffices
for integrability since the controlled state is square integrable.
In particular, taking $\lambda$ from \eqref{eq:J} gives
$V_f(Q)=\mathcal T_{\lambda,1}f$.

We want the controlled state in \eqref{eq:control} to end at $Y_1$.
This requires a random displacement of $Y_1-Z_1$. The displacement
problem in \cite[Theorem~2.1]{BZ} has a uniform time weight.
Here $\lambda$ may vanish on intervals. We allow a terminal error
with a quadratic penalty and compute the cost in terms of the
remaining mass $J(t)=\epsilon+\int_t^1\lambda(s)\,ds$. The terminal
mass $\epsilon$ will tend to zero.

\begin{lemma}[Cost of a displacement]\label{lem:displacement}
Let $J$ be positive, nonincreasing and polygonal on $[0,1]$.
Set $\lambda=-J'$ almost everywhere and $\epsilon=J(1)>0$.
In the Brownian filtration of $Z$, prescribe a displacement
$H=x+\int_0^1 v_t\,dZ_t$, where $x$ is constant, $v$ is
progressively measurable and $\E\int_0^1 v_t^2\,dt<\infty$. Then
\begin{equation}\label{eq:priceidentity}
 \min_{\int_0^1\lambda u\,dt+e=H}
 \left(\E\int_0^1\lambda(t)u_t^2\,dt+\frac{\E e^2}{\epsilon}\right)
 =\frac{x^2}{J(0)}+\int_0^1\frac{\E v_t^2}{J(t)}\,dt .
\end{equation}
Here $u$ is a progressive control, the terminal error $e$ is
$\mathcal F_1^Z$-measurable and the constraint holds almost surely.
\end{lemma}

\begin{proof}
Set $M_t=\E[H\mid\mathcal F_t^Z]$ and $M_{0-}=0$, so that
$dM$ includes an atom of size $x$ at zero. Choose
\[
 u_t=\int_{[0,t]}\frac{dM_s}{J(s)}
     =\frac{x}{J(0)}+\int_0^t\frac{v_s}{J(s)}\,dZ_s,\qquad
 e=\epsilon u_1.
\]
Stochastic Fubini applies since $1/J$ is bounded, $\lambda$ is
integrable and $v$ is square integrable. In $\int_0^1\lambda u\,dt+e$
the coefficient of $dM_s$ is $(\epsilon+\int_s^1\lambda(t)\,dt)/J(s)=1$,
including at zero. This proves feasibility and, by It\^o isometry,
gives the cost in \eqref{eq:priceidentity}. For a feasible
finite-cost variation $(p,r)$ with $\int_0^1\lambda p\,dt+r=0$,
half the cross term is
\[
 \E\int_0^1\lambda(t)u_t p_t\,dt+\E u_1 r
 =\E\left[u_1\left(\int_0^1\lambda(t)p_t\,dt+r\right)\right]=0,
\]
since $u$ is a martingale. The remaining quadratic term is
nonnegative, proving optimality.
\end{proof}

\subsection{The row and spin bounds}

\begin{proposition}[Comparison at a finite trial]\label{prop:alltrials}
Fix $k,q,\tau$ satisfying \eqref{eq:join}. Use the corresponding
$\Delta$ from that equation and $x,b,c$ from \eqref{eq:process}
for the pair in Lemma~\ref{lem:weighted-pair}. For any finite
path $Q$, put $J=J_Q$. If $f$ is Lipschitz, nonpositive and
zero on $[k,\infty)$, then
\begin{equation}\label{eq:alltrials}
 -2\tau V_f(Q)+\Delta
 \ \le\ \frac{\tau x^2}{J(0)}+\int_0^1\frac{b}{J}\,dt+\Delta
 \ \le\ \int_0^1\frac{c}{J}\,dt
 \ \le\ 2\mathcal S(Q).
\end{equation}
For $Q\equiv p\ne q$ the middle inequality has a strictly positive
gap independent of $f$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:weighted-pair} gives the middle inequality and
the strict gap. Both integrals are finite by \eqref{eq:remaining}.

\emph{Row bound.} Apply Lemma~\ref{lem:displacement} with
weight $J+\epsilon$, $\epsilon>0$, and target
$H=Y_1-Z_1=x+\int_0^1 v_t\,dZ_t$. Adding $\epsilon$ leaves
the slope $-J'=\lambda$ unchanged.
The resulting controlled state in \eqref{eq:control} ends at
$Y_1-e$. Since $Y_1\ge k$, we have $f(Y_1)=0$ and
\[
 f(Y_1-e)\ge-L|e|\ge-\frac{e^2}{2\epsilon}-\frac{\epsilon L^2}2,
 \qquad L=\operatorname{Lip}(f).
\]
Using the terminal cost in \eqref{eq:priceidentity} gives
\[
 -2\tau V_f(Q)\le \frac{\tau x^2}{J(0)+\epsilon}
       +\int_0^1\frac{b(t)}{J(t)+\epsilon}\,dt+\tau\epsilon L^2 .
\]
Let $\epsilon\downarrow0$ at fixed $f$ to obtain the first inequality.

\emph{Spin bound.} On the spin side we can choose the variance
profile $h$. Following the martingale test in
\cite[Lemma~2.2]{Mourrat}, fix $\epsilon>0$ and set
\[
 \xi(t)=\frac{\sqrt{c(t)}}{J(t)+\epsilon},\qquad
 \Lambda(t)=\int_0^t\xi(s)^2\,ds,\qquad h=\Lambda\circ Q .
\]
Since $0<c(t)\le1$ for $t<1$, $h$ is admissible and bounded.
Extend the variance in $U_h$ from $h_*$ to $\Lambda(1)$
with slope one, replacing $-h_*/2$ by $-\Lambda(1)/2$ in the
terminal function. This preserves $U_h$ because
$\E\cosh(y+\sqrt d\,G)=e^{d/2}\cosh y$.

In the original time variable $t$, the variance rate is $\xi(t)^2$
and the slope is $\lambda(t)$. Using $X_t$ as the control gives
the state equation
\[
 d\Theta_t=\xi(t)\,dW_t+\lambda(t)\xi(t)^2X_t\,dt,\qquad \Theta_0=0 .
\]
Indeed, applying It\^o's formula to the spin value at variance
time $\Lambda(t)$ introduces the same factor $\xi^2$ in the drift
and the quadratic cost. Since $X_1$ is a sign,
$\log(2\cosh\Theta_1)\ge X_1\Theta_1$. It\^o isometry and the
identities $\E w_t=\sqrt{c(t)}$ and $\E[X_1X_t]=\E X_t^2=t$
then give
\begin{align*}
 2U_h&\ge 2\E X_1\Theta_1-\int_0^1\lambda(t)\xi(t)^2t\,dt-\Lambda(1)\\
     &=\int_0^1(2\xi\sqrt c+\lambda\xi^2t-\xi^2)\,dt .
\end{align*}
Adding the pairing $\int_0^1 hQ$ from \eqref{eq:spin} now produces
the same weight as in the row bound. By Fubini, the coefficient of
$-\xi^2$ is almost everywhere
\[
 1-t\lambda(t)-\int_{\{u:Q(u)\ge t\}}Q(u)\,du=J(t).
\]
Consequently
\[
 2\mathcal S(Q)\ge\int_0^1(2\xi\sqrt c-J\xi^2)\,dt
 =\int_0^1 c\,\frac{J+2\epsilon}{(J+\epsilon)^2}\,dt .
\]
The integrand increases to $c/J$ as $\epsilon\downarrow0$, which
proves the last inequality.
\end{proof}

\subsection{Uniqueness of the scalar minimizers}\label{sec:unique}

Fix $q,\tau$ satisfying \eqref{eq:join}. For $0\le p<1$ with
$p\ne q$, apply \eqref{eq:alltrials} to $Q\equiv p$ and $f_{\beta,k}$.
The strict gap is independent of $\beta$, so Lemma~\ref{lem:constant}
preserves it as $\beta\to\infty$. Hence
\begin{equation}\label{eq:strict}
 B(p)-\tau L_k(p)>B(q)-\tau L_k(q).
\end{equation}
At any interior stationary point of $B/L_k$, take
$\tau=B(q)/L_k(q)$. The right side of \eqref{eq:strict} is zero,
so division by $L_k(p)>0$ shows that $q$ strictly minimizes
the ratio. Lemma~\ref{lem:interior} gives existence. The unique
minimizer $q(k)$ depends continuously on $k$, since the uniform
endpoint estimates keep minimizers in a compact subinterval of
$(0,1)$ locally and every limit point minimizes the limiting ratio.

Now fix $0<\tau\le\gamma_k$. The function $B-\tau L_k$ is
nonnegative everywhere, so each interior stationary point
satisfies \eqref{eq:join} and hence is a strict global minimizer
by \eqref{eq:strict}. Lemma~\ref{lem:interior} again gives existence.
Denote this unique point by $q_\tau(k)$.

\subsection{Passage to the full path space}\label{sec:fullpaths}

We now allow every overlap path from Section~\ref{sec:model},
including paths that reach one before the final rank. Retain
$\mathcal S$ from \eqref{eq:spin} and $\lambda,J_Q$ from
\eqref{eq:J}. For Lipschitz $f$, define $V_f(Q)$ by the control
supremum in \eqref{eq:control} with this $\lambda$ and $T=1$. For the hard constraint, set
\[
 V_{\infty,k}(Q)=\lim_{\beta\to\infty}V_{\widetilde f_{\beta,k}}(Q).
\]
Here $\widetilde f_{\beta,k}$ is $-\beta$ times the distance to
the half-line, as in \cite[Section~1.4]{FuSohn}. The limit
exists in $[-\infty,0]$ because the payoff decreases with $\beta$.

\begin{proposition}[Full path minimum]\label{prop:full}
For every path of finite spin cost,
$-\infty<V_{\infty,k}(Q)\le-L_k(0)<0$. For $0<\tau\le\gamma_k$,
\begin{align}
 \inf_{Q:\,\mathcal S(Q)<\infty}
       \{\mathcal S(Q)+\tau V_{\infty,k}(Q)\}
  &=\min_{0\le p<1}\{B(p)-\tau L_k(p)\},\label{eq:fullentropy}\\
 \inf_{Q:\,\mathcal S(Q)<\infty}
       \frac{\mathcal S(Q)}{-V_{\infty,k}(Q)}
  &=\gamma_k .\label{eq:fullratio}
\end{align}
Constant paths at the corresponding scalar minimizers attain these
infima.
\end{proposition}

\begin{proof}
We first control the error from approximating a path. For
$L$-Lipschitz $f$, write $\operatorname{clip}(v)=\max(-L,\min(v,L))$.
Replacing $u_t$ by $\operatorname{clip}(u_t)$ in
\eqref{eq:control} saves at least
$L\int\lambda|u-\operatorname{clip}(u)|$ in cost on each path.
This covers any loss in terminal payoff. For a fixed clipped
control, changing the coefficient from $\lambda_1$ to $\lambda_2$
changes the expected terminal payoff by at most
$L^2\|\lambda_1-\lambda_2\|_1$ and the cost by at most half as
much. Taking suprema gives, as in \cite[Lemma~8.1]{FuSohn},
\begin{equation}\label{eq:stability}
 |\mathcal T_{\lambda_1,T} f-\mathcal T_{\lambda_2,T} f|
 \le\tfrac32 L^2\|\lambda_1-\lambda_2\|_{L^1[0,T]} .
\end{equation}
Thus \eqref{eq:control} agrees with the continuous extension from
step functions. The spin supremum is unchanged if we allow any
bounded nonnegative nondecreasing profile $h$. Round its values
down on a fine grid and extend both spin recursions to a common
final variance with slope one. By Fubini, the $L^1$ distance
between the distribution functions under uniform rank equals
the integral of the rounding error in $h$. Apply
\eqref{eq:stability} with $L=1$ to the spin recursion and pass to
the limit in the linear pairing. In the notation of
\cite[equations~(2), (4)--(5)]{FuSohn}, this gives
$\mathcal S(Q)=\log 2+A_{\rm I}(Q)$ and $V_f(Q)=\Phi_f(Q)$.

For each integer $n\ge1$, put $Q_n(1)=1$ and for $0\le u<1$ set
\[
 Q_n(u)=2^{-n}\min\{\lfloor2^n Q(u)\rfloor,2^n-1\}.
\]
The finite paths $Q_n$ increase to $Q$. Their distribution
functions $\lambda_n$ satisfy $\lambda_n\ge\lambda$ and
$\|\lambda_n-\lambda\|_1=\int_0^1(Q-Q_n)\,du\le2^{-n}$.
Since $h\ge0$ in \eqref{eq:spin}, $\mathcal S(Q_n)\le\mathcal S(Q)$.
Take $q$ minimizing $B-\tau L_k$ and apply
Proposition~\ref{prop:alltrials} at $Q_n$ with
$f=\widetilde f_{\beta,k}$. Letting $n\to\infty$ at fixed $\beta$
and using \eqref{eq:stability} yields
\[
 \mathcal S(Q)+\tau V_{\widetilde f_{\beta,k}}(Q)
 \ge \tfrac12\Delta=B(q)-\tau L_k(q).
\]
For a fixed path of finite spin cost, this bounds the decreasing
row values from below. For an upper bound, replace the slope by
one throughout. Each transform is nondecreasing in its slope by
convexity of the log moment generating function, and
\eqref{eq:stability} extends this order from step functions to
general paths. At slope one the limit is $\log\Phi(-k)$.

Letting $\beta\to\infty$ gives both bounds on the hard row value
and the lower bound in \eqref{eq:fullentropy}. The constant path
$q$ attains equality. At $\tau=\gamma_k$ the right side of
\eqref{eq:fullentropy} is zero, so division by the positive
quantity $-V_{\infty,k}(Q)$ gives \eqref{eq:fullratio}.
\end{proof}

This evaluates the capacity formula in \cite[Theorem~1.8]{FuSohn}
for $[k,\infty)$. We took the hard limit separately for each path.
For the pressure estimates in Section~\ref{sec:feasibility},
\eqref{eq:isingpressure} and the finite-path comparison suffice.

\subsection{Stability and all cases of equality}\label{sec:equality}

\paragraph{A bound for every path.}
We prove Theorem~\ref{th:paths} by retaining both integrals in
the weighted comparison and evaluating the boundary term at time one.
Fix $0<\tau\le\gamma_k$, $q=q_\tau(k)$, $R=1-q$,
$\Sigma=\Sigma_k(\tau)$ and $\Delta=2\Sigma$. For a path $Q$
of finite spin cost, let $J=J_Q$. If $Q=1$ almost everywhere,
testing $h\equiv H$ as $H\to\infty$ gives spin cost at least
$\E\log(2\cosh(\sqrt H G))\to\infty$. Consequently
\[
 0<J(0)(1-t)\le J(t)\le1-t,\qquad 0\le t<1,
\]
by concavity and \eqref{eq:J}. Hence $\chi(t)=(1-t)/J(t)$ is
bounded and nonincreasing, with $\chi_*:=\chi(1-)\ge1$. In fact,
\[
 \chi_*^{-1}=\lim_{t\uparrow1}\frac{J(t)}{1-t}
   =\lim_{t\uparrow1}\int_0^1
        \min\left\{1,\frac{1-Q(u)}{1-t}\right\}du
   =|\{u:Q(u)<1\}|
\]
by dominated convergence. Thus $\chi_*^{-1}$ is the fraction of
ranks below overlap one. Both $b/J$ and $c/J$ are integrable
by \eqref{eq:remaining} and $J(t)\ge J(0)(1-t)$.

For the finite approximations in Section~\ref{sec:fullpaths},
$J_{Q_n}\downarrow J$. Apply monotone convergence separately to
the $b$ and $c$ integrals in the outer inequalities of
\eqref{eq:alltrials}. Using $\mathcal S(Q_n)\le\mathcal S(Q)$
and \eqref{eq:stability}, we obtain
\[
 2\big(\mathcal S(Q)+\tau V_f(Q)\big)
 \ge \int_0^1\frac{c(t)-b(t)}{J(t)}\,dt-\frac{\tau x^2}{J(0)}
\]
for every $f$ as in Proposition~\ref{prop:alltrials}. Pass to
the hard limit by setting $f=\widetilde f_{\beta,k}$ and sending
$\beta\to\infty$ at fixed $Q$. Use \eqref{eq:prefix-gap} on
$[0,q]$ and integrate $\chi\,dD$ over $[q,T]$ as in
\eqref{eq:suffix-gap}. As $T\uparrow1$, the product $\chi(T)D(T)$
tends to $\chi_*\Delta$. Recalling
$\mathcal F_{\tau,k}=\mathcal S+\tau V_{\infty,k}$, we obtain
\begin{align}
 2\big(\mathcal F_{\tau,k}(Q)-\Sigma\big)
 &\ge \int_0^q(c-b)\left(\frac1{J(t)}-\frac1{J(0)}\right)dt
    \notag\\
 &\quad+\int_{(q,1)}D(t)\,(-d\chi(t))+(\chi_*-1)\Delta .
 \label{eq:gap-all}
\end{align}
All three terms are nonnegative. The endpoint term must be
computed for $Q$ itself. Every finite approximation has $\chi_*=1$,
but for $Q_{q,r}$ we have $J(t)=r\min\{R,1-t\}$ and $\chi_*=1/r$.
Both integrals then vanish. The endpoint term accounts for the
entire gap, as \eqref{eq:frozen} below confirms.

\paragraph{Positive entropy.}
The first term controls ranks where $Q$ is below $q$.
Recall $\rho=1/(2\log2)$ from Lemma~\ref{lem:weighted-pair}. On $[0,q]$ the rate bounds give
$c-b\ge c(q)-b(q)\ge\rho\Delta+(\rho-2/3)V(q)$.
Since $J(t)\le J(0)\le1$,
\[
 \frac1{J(t)}-\frac1{J(0)}\ge J(0)-J(t)
   =\int_0^1(t-Q(u))_+\,du .
\]
Integrating in $t$ from zero to $q$ gives the lower bound
$\frac12\rho\Delta\int_0^1(q-Q(u))_+^2\,du$ for the first term
of \eqref{eq:gap-all}.

The other two terms control ranks where $Q$ exceeds $q$.
For $q<t<1$, put $z=(1-t)/R$ as in \eqref{eq:cumulative}.
That inequality and the tangent bound
$1-z^\rho\ge\rho(1-z)$ yield $D(t)\ge\rho\Delta(t-q)/R$.
By Fubini,
$\int_{(q,1)}(t-q)(-d\chi(t))=\int_q^1(\chi(t)-\chi_*)\,dt$.
Using $\rho<1$, the last two terms in \eqref{eq:gap-all} therefore
sum to at least
\[
 \frac{\rho\Delta}{R}\int_q^1(\chi(t)-1)\,dt
 \ \ge\ \frac{\rho\Delta}{2R^2}\int_0^1(Q(u)-q)_+^2\,du .
\]
The second inequality uses
$\chi(t)-1=J(t)^{-1}\int_0^1(Q(u)-t)_+\,du$ and $J(t)\le R$
on this interval. Adding the two bounds and substituting
$\Delta=2\Sigma$ proves the lower bound in \eqref{eq:quadratic}. The argument also
applies with $V_f$ in place of $V_{\infty,k}$ whenever $f$
satisfies the hypotheses of Proposition~\ref{prop:alltrials}. For $\Sigma>0$
the bound forces every minimizing sequence for the hard objective
to converge to $q$ in $L^2$.

\paragraph{Zero entropy.}
At $\tau=\gamma_k$, Proposition~\ref{prop:full} makes equality
in the capacity ratio equivalent to $\mathcal F_{\tau,k}(Q)=0$.
Both integrals in \eqref{eq:gap-all} must then vanish.
Since $c-b>0$ on $[0,q]$, the first forces $J$ to be constant
there by continuity. Since $D>0$ on $(q,1)$, the second forces
$-d\chi$ to vanish on every compact subinterval of $(q,1)$.
Thus $\chi$ is constant after $q$. Continuity at $q$ gives
\[
 J(t)=r\min\{1-q,1-t\},\qquad r=1/\chi_*\in(0,1].
\]
The distribution function $\lambda$ equals $-J'$ almost everywhere.
By right continuity, $\lambda$ is zero below $q$ and equals $r$
on $[q,1)$. Under uniform rank, $Q$ therefore has mass $r$ at $q$
and $1-r$ at one. Monotonicity determines $Q$ up to null sets.

\paragraph{Evaluation on the candidate paths.}
To prove the converse, we evaluate both recursions on $Q_{p,r}$
for any $0\le p<1$. We claim
\begin{equation}\label{eq:frozen}
 \mathcal S(Q_{p,r})=\frac{B(p)}r,\qquad
 V_{\infty,k}(Q_{p,r})=-\frac{L_k(p)}r,\qquad 0<r\le1 .
\end{equation}
For $r=1$ this is Lemma~\ref{lem:constant}. For $r<1$ the row
recursion has slopes $0,r$ and variances $p,1-p$. In the inner
transform, $e^{r\widetilde f_{\beta,k}}$ decreases to the half-line
indicator. Taking the logarithm of its conditional mean and then
the outer expectation as in Lemma~\ref{lem:constant} leaves the
factor $1/r$ in the second identity.

For the spin term, Lemma~\ref{lem:block} reduces $h$ to two
values $H,H+d$ with $H,d\ge0$. The objective becomes
\[
 \frac1r\E_G\log\left[e^{-r^2d/2}
   \E_{G'}(2\cosh(\sqrt H G+\sqrt d\,G'))^r\right]
 -\frac{r(1-p)H}{2}.
\]
For $y\in\R$,
$0\le 2\cosh(ry)-(2\cosh y)^r\le1$ by subadditivity of
$x^r$ on the positive axis and $(2\cosh y)^r\ge e^{r|y|}$.
The expression inside the logarithm is thus between
$2\cosh(r\sqrt H G)-e^{-r^2d/2}$ and $2\cosh(r\sqrt H G)$.
The resulting error in the logarithm tends uniformly to zero as
$d\to\infty$. Taking the supremum first over $d$ and then over
$r\sqrt H$ proves the first identity. For $p=q(k)$ the two
terms in the critical objective now cancel for every $r$.

\paragraph{The exact profile near capacity.}
We now sharpen the bound. Combining the second integral with
the endpoint term controls deviations above $q$. Adding the first
integral accounts for deviations below $q$ and gives the exact
denominator $1-I$. The strict inequality in
\eqref{eq:cumulative} also controls the distance to the jump paths.
With $\rho=1/(2\log2)$ and $\eta_0=2/3$ as before, set
\begin{equation}\label{eq:profile-constants}
 A_0=\rho\Delta+(\rho-\eta_0)V(q),\qquad
 e_0=A_0-\frac{2\Delta}{1-q^2}.
\end{equation}
The bound $c-b\ge A_0$ on $[0,q]$ holds at every
$0<\tau\le\gamma_k$. As $\tau\uparrow\gamma_k$,
$q_\tau(k)\to q(k)\in(0,1)$ by uniqueness and the locally uniform
coercivity in Lemma~\ref{lem:interior}. By \eqref{eq:surplus},
$V(q)$ has a strictly positive limit, whereas $\Delta\to0$.
Thus we may choose $\delta_k\in(0,\gamma_k)$ and $c_k>0$ so that
$e_0\ge 8c_k$ for $\gamma_k-\delta_k\le\tau\le\gamma_k$.
For the rest of the profile argument restrict $\tau$ to this interval.

Let $P$ denote $Q(u)$ for a uniform rank $u$. Write
\[
 I_-=\E(q-P)_+^2,\quad I_+=R^{-2}\E(P-q)_+^2,\quad
 I=I_-+I_+,\quad
 \mathcal D_q(Q)=\inf_{0<r\le1}\|Q-Q_{q,r}\|_2^2 .
\]
The integrand in $I_q$ equals one only at $P=1$. Finite spin cost
gives $\Pr(P<1)>0$, so $I<1$. Moreover,
\[
 \mathcal D_q(Q)=\E\min\{(P-q)^2,(1-P)^2\}.
\]
Indeed, rounding each value to the nearer of $q$ and one, resolving
ties in favor of $q$, gives a single jump by monotonicity. If all
values round to one, take $r\downarrow0$ in the infimum.

\emph{The first integral.}
Since $J(0)-J(t)=\E(t-P)_+$ and $J(t)\le J(0)$,
\begin{align}
 \int_0^q(c-b)\left(\frac1{J(t)}-\frac1{J(0)}\right)dt
 &\ge\frac{A_0 I_-}{2J(0)^2}\notag\\
 &\ge\frac{\Delta I_-}{(1-I_+)(1-I)}+\frac{e_0}{2}I_- .
 \label{eq:sharp-prefix}
\end{align}
For the last step, $(P-q)_+/R\le P\le1$ implies
$J(0)=1-\E P\le1-I_+$. Also
$I_-\le q^2\Pr(P<q)\le q^2(1-I_+)$, whence
$1-I\ge(1-q^2)(1-I_+)$. Thus
$(1-q^2)J(0)^2\le(1-I_+)(1-I)$, as required after substituting
\eqref{eq:profile-constants}.

\emph{The second integral and the endpoint.}
For $q<t<1$ put $z=(1-t)/R$. By \eqref{eq:cumulative},
\[
 D(t)\ge\Delta(1-z^\rho)+V(q)(z^{\eta_0}-z^\rho)
       \ge\Delta(1-z^2)+e_0 z(1-z).
\]
Indeed the tangent inequalities at one give
$z^{\eta_0}-z^\rho\ge(\rho-\eta_0)z^\rho(1-z)$ and
$z^\rho-z^2\le(2-\rho)z^\rho(1-z)$.
The coefficient of $z^\rho(1-z)$ left after subtracting
$\Delta(1-z^2)$ is at least $A_0-2\Delta\ge e_0>0$,
and $z^\rho\ge z$.

To see why the endpoint matters, take the probability measure
$d\omega=2(1-t)\,dt/R^2$ on $(q,1)$. Integration by parts cancels
the contribution of $\chi_*$ in \eqref{eq:gap-all}. Jensen's
inequality then yields
\begin{align*}
 \int_{(q,1)}(1-z^2)(-d\chi)+\chi_*-1
   &=\int\chi\,d\omega-1\\
   &\ge\frac{1}{\int\chi^{-1}\,d\omega}-1=\frac{I_+}{1-I_+}.
\end{align*}
The last identity follows from $J(t)=1-t-\E(P-t)_+$, since
$\int\chi^{-1}\,d\omega=2R^{-2}\int_q^1J(t)\,dt=1-I_+$.

\emph{The distance to the family.}
On compact subintervals of $[0,1)$, $\chi$ is absolutely continuous.
Almost everywhere,
\[
 -\chi'(t)=\frac{\E[(1-P)\one_{\{P>t\}}]}{J(t)^2}
      \ge\frac{\E[(1-P)\one_{\{P>t\}}]}{(1-t)^2}.
\]
Apply Tonelli's theorem to the remaining integral of $z(1-z)$
against $-d\chi$. For $q<p<1$ put $y=(1-p)/R$. After
exchanging the order of integration, the integrand at $P=p$
is at least
\[
 y\int_y^1\frac{1-z}{z}\,dz
 \ \ge\ \tfrac12 y(1-y)^2
 \ \ge\ \tfrac14\min\{y^2,(1-y)^2\}
 \ \ge\ \tfrac14\min\{(p-q)^2,(1-p)^2\}.
\]
At $p=1$ the last minimum is zero. For $p\le q$ the corresponding
squared distance is $(q-p)^2$, already controlled by
\eqref{eq:sharp-prefix}. Adding the bounds in \eqref{eq:gap-all}
and using
\[
 \frac{I_-}{(1-I_+)(1-I)}+\frac{I_+}{1-I_+}=\frac{I}{1-I}
\]
gives
$2(\mathcal F_{\tau,k}(Q)-\Sigma)\ge
\Delta I/(1-I)+(e_0/4)\mathcal D_q(Q)$.
This proves \eqref{eq:profile-gap}.

By \eqref{eq:frozen}, $Q_{q,1-x}$ has $I=x$ and excess cost
$\Sigma x/(1-x)$. Thus every minimizer at this deviation must
satisfy $\mathcal D_q(Q)=0$. Its only values are $q$ and one
almost everywhere. The mass at one is $x$, so monotonicity fixes
the path. This proves \eqref{eq:profile} including at capacity.
Below capacity in the stated interval, dividing by $x>0$ and
letting $x\downarrow0$ gives $C_{\rm opt}=\Sigma$.

\paragraph{Sharpness over all subcritical loads.}
For any $0<\tau<\gamma_k$, the trial $Q_{q,r}$ has excess
$\Sigma(1-r)/r$ and $I_q=1-r$. Letting $r\uparrow1$ gives
$C_{\rm opt}\le\Sigma$ for every such load.
At small loads, constant trials $p>q$ give a stronger upper bound.
By stationarity, letting $p\downarrow q$ yields
\[
 \frac{\Sigma}{4\log2}\le C_{\rm opt}(\tau,k)
 \le\frac{R^2}{2}\big(B''(q)-\tau L_k''(q)\big).
\]
Here and below primes on $B$ and $L_k$ denote overlap derivatives.
Since $B\ge\gamma_k L_k$,
\[
 (1-\tau/\gamma_k) B(q)\le\Sigma\le\log2-\tau L_k(0).
\]
By \eqref{eq:scalar-derivatives}, $B$ is strictly increasing and
$B(0)=\log2$. Hence $q\to0$ and $\Sigma\to\log2$ as $\tau\downarrow0$.

For $v=u_q^2$ the derivative of $\E\tanh^2(\sqrt v\,G)$ in $v$
tends to one at zero by domination by $G^2$. Thus $2B'(q)=v$
and \eqref{eq:inner} give $B''(q)\to1/2$. For the row term,
$(\partial_t+\tfrac12\partial_{yy})g_t=-g_t\partial_y g_t$
by the backward heat equation. As in \eqref{eq:scalar-derivatives},
apply It\^o's formula to the square along Brownian motion. Writing
$g=g_q(\sqrt q\,G)$ and $g_y=\partial_y g_q(\sqrt q\,G)$ gives
\[
 2L_k''(q)=\E[g_y^2-2g^2 g_y].
\]
This remains bounded near zero by \eqref{eq:trunc} and the inverse
Mills bound on $g$. Consequently $C_{\rm opt}(\tau,k)\to1/4$,
which proves the low-load assertion of Theorem~\ref{th:paths}.
\hfill$\square$

\paragraph{Selection of the jump rank.}
The profile also controls sequences of paths as the load approaches
capacity. Fix $k$, put $q_*=q(k)$ and let $\tau_n\uparrow\gamma_k$
with $\tau_n<\gamma_k$. Write $\Sigma_n=\Sigma_k(\tau_n)$.
For any paths $Q_n$ of finite spin cost converging to $Q$ in $L^2$,
\begin{equation}\label{eq:selection}
 \liminf_{n\to\infty}
 \frac{\mathcal F_{\tau_n,k}(Q_n)-\Sigma_n}{\Sigma_n}
 \ \ge\
 \begin{cases}
 (1-r)/r,&Q=Q_{q_*,r},\quad 0<r\le1,\\
 +\infty,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, if the lower limit is finite, take a subsequence realizing it.
With $q_n=q_{\tau_n}(k)$, \eqref{eq:profile-gap} gives
$\mathcal D_{q_n}(Q_n)\to0$. Since $q_n\to q_*$, the limit takes
only the values $q_*$ and one almost everywhere. It is nondecreasing
up to null sets, so it has a single jump at some $r\in[0,1]$,
allowing provisionally the all-one path at $r=0$. Then
$I_{q_n}(Q_n)\to1-r$. The first term in \eqref{eq:profile-gap}
excludes $r=0$ and yields \eqref{eq:selection}. For each $r>0$,
$Q_n=Q_{q_n,r}$ attains the bound by \eqref{eq:frozen}.
In particular an excess $o(\Sigma_n)$ forces convergence to the
constant path $q_*$, since
$\|Q_n-q_n\|_2^2\le I_{q_n}(Q_n)\to0$.

For $\tau>\gamma_k$, taking $p=q(k)$ and $r\downarrow0$ in
\eqref{eq:frozen} gives
$\inf_Q\mathcal F_{\tau,k}(Q)=-\infty$ over paths of finite spin cost.
\section{From pressure to exact signings and their fields}\label{sec:feasibility}

For $\beta>0$, set $p_{N,\beta,k}=p_N(-\beta\ell_k)$, with
$\ell_k(y)=\min\{1,(k-y)_+\}$. Each feasible signing contributes
one to the partition sum, so this pressure bounds the normalized
log count from above. We take the dimension
to infinity at fixed penalty strength before sending $\beta$ to
infinity. At and below capacity,
\begin{equation}\label{eq:hardpressure}
 \lim_{\beta\to\infty}\lim_{N\to\infty}\E p_{N,\beta,k}
 =\Sigma_k(\alpha),\qquad 0<\alpha\le\gamma_k .
\end{equation}
Indeed, let $q$ minimize $B-\alpha L_k$. For fixed $\beta$,
\eqref{eq:alltrials} bounds the infimum in \eqref{eq:isingpressure}
from below by $\Delta/2=\Sigma_k(\alpha)$. The constant trial
$q$ bounds it from above by $B(q)+\alpha V_{f_{\beta,k}}(q)$.
By Lemma~\ref{lem:constant} this upper bound decreases to the lower
bound as $\beta\to\infty$.

\subsection{Exclusion above the threshold}

Suppose $\alpha>\gamma_k$. The constant path $q(k)$ gives
$B(q(k))-\alpha L_k(q(k))<0$ in the large-penalty limit.
Hence some fixed $\beta>0$ and $\epsilon>0$ satisfy
$\E p_{N,\beta,k}\le-2\epsilon$ for all large $N$.
Let $Z_N$ be the minimum average clipped deficit in
\eqref{eq:exclusion}. Retaining a single minimizing signing in
the partition function gives $p_{N,\beta,k}\ge-\beta(M/N)Z_N$.
Changing one row changes the pressure by at most $\beta/N$.
For $M/N\le2\alpha$, bounded differences therefore give
\[
 \Pr\{Z_N\le\epsilon/(2\alpha\beta)\}
 \le\Pr\{p_{N,\beta,k}\ge-\epsilon\}
 \le\exp\left(-\frac{2\epsilon^2N^2}{M\beta^2}\right).
\]
Choosing $c$ small enough to satisfy both bounds gives \eqref{eq:exclusion}.

\subsection{Squared deficits under the Gibbs measure}

Suppose $\alpha<\gamma_k$. By Lemma~\ref{lem:interior}, we can
increase the margin to some $\kappa>k$ with $\alpha<\gamma_\kappa$.
The extra margin allows for errors in correction and rounding.
Given the matrix, let $\langle\cdot\rangle$ denote expectation
over signings with weights proportional to
$\exp(-\beta\sum_i\ell_\kappa((As)_i))$. Define the
\emph{unclipped} deficits and their mean square by
\[
 D_i(s)=(\kappa-(As)_i)_+,\qquad
 D^2(s)=\frac1M\sum_{i=1}^M D_i(s)^2 .
\]
The pressure controls the average clipped deficit. Repair requires
a bound on the mean square, so we must also control violations
larger than one. For this we sample a signing without using the
row whose deficit we wish to bound.

\begin{lemma}[Mean squared deficit]\label{lem:gibbs}
For every $T\ge1$ and fixed $\beta>0$,
\begin{equation}\label{eq:gibbs}
 \limsup_{N\to\infty}\E\langle D^2(s)\rangle
 \le \frac{T^2\log 2}{\alpha\beta}+\frac{C_{\kappa,K_0}}{T^2}.
\end{equation}
In particular $\lim_{N\to\infty}\E\min_s D^2(s)=0$.
\end{lemma}

\begin{proof}
The Shannon entropy of the Gibbs weights satisfies
\[
 Np_{N,\beta,\kappa}
  +\beta\sum_i\langle\min(1,D_i)\rangle\le N\log 2 .
\]
For fixed $\beta$, the limiting expected pressure is at least
$\Sigma_\kappa(\alpha)>0$. Thus the expected Gibbs average of
$M^{-1}\sum_i\min(1,D_i)$ has limit superior at most
$(\log 2)/(\alpha\beta)$.

To handle large deficits, omit row $i$ from the Gibbs weights
and denote the resulting average by $\langle\cdot\rangle_{-i}$.
For every nonnegative nondecreasing $h$,
\[
 \langle h(D_i)\rangle
 =\frac{\langle h(D_i)e^{-\beta\min(1,D_i)}\rangle_{-i}}
        {\langle e^{-\beta\min(1,D_i)}\rangle_{-i}}
 \le\langle h(D_i)\rangle_{-i}
\]
because the penalty weight is nonincreasing in $D_i$. Conditional
on the other rows, a signing sampled from the reduced measure is
independent of row $i$. For any fixed signing, expansion of the
fourth power gives $\E|(As)_i|^4\le3+N^{-2}\sum_j\E\Xi_{ij}^4$.
Since $D_i^4\le8(|\kappa|^4+|(As)_i|^4)$, it follows that
$\E\langle D_i^4\rangle_{-i}\le C_{\kappa,K_0}$.

Apply this comparison to $h(y)=y^2\one_{\{y>T\}}$ for $y\ge0$,
using $h(y)\le y^4/T^2$. For $0\le y\le T$ we have
$y^2\le T^2\min(1,y)$. Adding these estimates
gives \eqref{eq:gibbs}. The minimum is at most the Gibbs average,
so the final assertion follows by sending $\beta$ to infinity
and then $T$ to infinity.
\end{proof}

\subsection{Repair at a larger margin}

Let $d=\kappa-k>0$. We reserve $d/2$ for correction and $d/4$
for rounding, leaving slack $d/4$ in the final solution.
Apply Lemma~\ref{lem:repair} in Appendix~\ref{sec:repair} with
$B_0>\max\{1,\alpha\}$, so that $M/N\le B_0$ for all large $N$.
First choose $\delta\in(0,1/4)$ small enough that the rounding
loss in \eqref{eq:rounding} is below $d/4$ for all large $N$.
Then choose
\begin{equation}\label{eq:theta}
 0<\theta<\min\{\delta/8,\ d/[2(1+|\kappa|)]\}.
\end{equation}
With $k_0=\kappa$ and $k_1=k+d/2$, the slack in the correction
step is $\zeta=(1-\theta)k_0-k_1=d/2-\theta\kappa>0$. In particular,
$\zeta\ge d/2$ if $\kappa\le0$. Write $\|\cdot\|_2$ for the
Euclidean norm. The residual $r(v)$ below measures the fraction
of the maximal squared norm missing at $v$. The lemma gives a
fixed $\epsilon_0>0$ such that every $v\in[-1,1]^N$ satisfying
\[
 r(v):=1-\|v\|_2^2/N\le\delta/2,\qquad
 \|(\kappa\one-Av)_+\|_2\le\epsilon_0\sqrt N
\]
can be moved to $x$ with $Ax\ge(k+d/2)\one$ and
$r(x)\le r(v)+4\theta\le\delta$. Rounding $x$ gives a signing
with all fields at least $k+d/4$.

For a signing $v$ minimizing $D^2$, we have $r(v)=0$ and
$\|(\kappa\one-Av)_+\|_2^2/N=(M/N)D^2(v)\to0$ in probability
by Lemma~\ref{lem:gibbs} and Markov's inequality. Hence we can
take $b=d/4$ in Theorem~\ref{th:storage}. Together with the
exclusion bound and Sections~\ref{sec:unique}--\ref{sec:fullpaths},
this proves the theorem.

\subsection{Counting signings after repair}

For the upper bound in Theorem~\ref{th:count}, use
$N^{-1}\log\mathcal N_N(k)\le p_{N,\beta,k}$ for every $\beta$.
Given $\epsilon>0$, first choose $\beta$ large in
\eqref{eq:hardpressure} and then apply Proposition~\ref{prop:pressure}
at this fixed $\beta$ to obtain
\[
 \Pr\{N^{-1}\log\mathcal N_N(k)>\Sigma_k(\alpha)+\epsilon\}\longrightarrow0 .
\]

For the lower bound we must control the multiplicity of repair.
Fix $\kappa$ as above and a relative Hamming radius
$0<\rho_{\rm H}<1/2$. For each signing $v$ that meets the repair
conditions and its repaired signing $z$, Lemma~\ref{lem:repair}
gives
\[
 2\sqrt{\#\{j:z_j\ne v_j\}}=\|z-v\|_2
 \le 2\theta\sqrt N+2\sqrt{\theta N}+O(1).
\]
Choose $\theta$ in \eqref{eq:theta} so small that
$(\theta+\sqrt\theta)^2<\rho_{\rm H}$, then fix the corresponding
$\epsilon_0$. Set $u=\epsilon_0^2/(2\alpha)$ and
$\mathcal G_N=\{s:D^2(s)\le u\}$. Since $M/N\le2\alpha$ for
large $N$, every member of $\mathcal G_N$ meets the repair
conditions on the uniform matrix event. Thus the Hamming balls
of radius $\rho_{\rm H} N$ around exact solutions at $k$ cover
$\mathcal G_N$. With $H_{\rm b}$ the binary entropy from
Section~\ref{sec:entropies}, each ball contains at most
$\exp(N H_{\rm b}(\rho_{\rm H}))$ signings. Hence
\begin{equation}\label{eq:hamming}
 |\mathcal G_N|\le \mathcal N_N(k)\exp(N H_{\rm b}(\rho_{\rm H})).
\end{equation}

It remains to show that $\mathcal G_N$ is large. Given any failure
tolerance $\eta>0$, first choose $T$ and then $\beta$ large enough
that the bound in \eqref{eq:gibbs} is below $u\eta/2$. Keep both
fixed as $N\to\infty$. Markov's inequality gives
\[
 \limsup_N\Pr\{\langle\one_{\mathcal G_N}\rangle<1/2\}
 \le (2/u)\limsup_N\E\langle D^2\rangle\le\eta .
\]
Whenever $\mathcal G_N$ carries at least half the Gibbs mass,
$|\mathcal G_N|\ge\tfrac12\exp(Np_{N,\beta,\kappa})$, since each
unnormalized weight is at most one. For every fixed $\epsilon>0$
the pressure exceeds $\Sigma_\kappa(\alpha)-\epsilon$ with high
probability. Applying \eqref{eq:hamming} and absorbing the factor
$1/2$ into a second $\epsilon$ gives
\[
 \limsup_N\Pr\left\{\frac1N\log\mathcal N_N(k)
   <\Sigma_\kappa(\alpha)-H_{\rm b}(\rho_{\rm H})-2\epsilon\right\}\le\eta .
\]
The event on the left depends on neither $\beta$ nor $T$.
We may therefore let $\eta\downarrow0$, even though the choices
of $T$ and $\beta$ depend on $\eta$. Finally let $\rho_{\rm H}\downarrow0$,
$\kappa\downarrow k$ and $\epsilon\downarrow0$, using continuity
in Lemma~\ref{lem:interior}. This proves Theorem~\ref{th:count}.
\hfill$\square$

\paragraph{Approaching the critical load.}
The limiting load alone cannot determine feasibility at capacity.
For each $N$, take the first $M$ rows of a common array with
$N$ columns and independent entries satisfying \eqref{eq:entries},
so that varying $M$ preserves the laws of the shared rows.
For large integers $j$, put $\alpha_j^\pm=\gamma_k\pm1/j$.
By Theorem~\ref{th:storage}, choose strictly increasing $n_j$ so
that for all $N\ge n_j$ the probability of feasibility is below
$1/j$ at $\lfloor\alpha_j^+N\rfloor$ rows and above $1-1/j$ at
$\lfloor\alpha_j^-N\rfloor$ rows. Use these row counts on each
interval $n_j\le N<n_{j+1}$. The two loads approach $\gamma_k$,
but their feasibility probabilities tend to zero and one,
respectively. Along the first sequence the normalized log count is
$-\infty$ with high probability although the critical variational
value is zero.

\subsection{Empirical fields of exact and approximate solutions}\label{sec:field-proof}

\begin{proof}[Proof of Theorem~\ref{th:fields}]
Fix $0<\alpha\le\gamma_k$ and write $q=q_\alpha(k)$, $R=1-q$,
$\pi=\pi_{k,q}$ and $\Sigma=\Sigma_k(\alpha)$.
For $H\sim N(0,q)$ let $\pi_h$ be the law of $h+\sqrt R\,G'$
conditioned to be at least $k$. Then $\pi=\E_H\pi_H$ by
\eqref{eq:mixture}, with finite second moment by
Section~\ref{sec:row-process}. We first bound the number of signings
with an atypical average of one test function. We then show that
finitely many tests detect all $W_1$ deviations of size at least $w$.

\emph{One test function.}
Let $f$ be bounded and $1$-Lipschitz. For fixed $t,\beta>0$
use the potential $-\beta\ell_k+tf$ in Proposition~\ref{prop:pressure}.
The constant path $q$ and Lemma~\ref{lem:constant} bound the
limiting pressure from above by
\[
 B(q)+\alpha\,\E_H\log\E_{G'}
    \exp\{-\beta\ell_k(H+\sqrt R\,G')+tf(H+\sqrt R\,G')\}.
\]
As $\beta\uparrow\infty$ this decreases to
\begin{equation}\label{eq:field-tilt}
 \Sigma+\alpha\,\E_H\log\pi_H(e^{tf})
 \ \le\ \Sigma+\alpha t\pi f+\tfrac12\alpha R t^2 .
\end{equation}
Indeed, for each $H$ the inner expectation decreases to
$P_q(H)\pi_H(e^{tf})$, and the absolute value of its logarithm
is bounded by $-\log P_q(H)+t\|f\|_\infty$, an integrable variable.

To prove the inequality in \eqref{eq:field-tilt}, write
$\bar\Phi=1-\Phi$ and fix $h$. The map $x\mapsto h+\sqrt R\,z(x)$,
where
\[
 z(x)=\bar\Phi^{-1}\!\left(
           \bar\Phi((k-h)/\sqrt R)\bar\Phi(x)\right),
\]
sends a standard normal to $\pi_h$. We have $z(x)\ge x$.
The normal hazard function $m_0=\varphi/\bar\Phi$ is increasing,
since $m_0'(x)=m_0(x)(m_0(x)-x)>0$ by the conditional mean formula.
Thus $z'(x)=m_0(x)/m_0(z(x))\le1$.
The composition $F(x)=f(h+\sqrt R\,z(x))$ is $\sqrt R$-Lipschitz.
For a standard Brownian motion $Z$, the martingale
$\E[F(Z_1)\mid Z_r]$ is the heat extension of $F$ evaluated at $Z_r$.
Its spatial derivative is bounded by $\sqrt R$. By It\^o's formula
up to times $r<1$ and $L^2$ convergence at one, the centered
variable $F(Z_1)-\E F(Z_1)$ is a stochastic integral with quadratic
variation at most $R$. The exponential martingale inequality gives
$\log\pi_h(e^{tf})\le t\pi_h f+Rt^2/2$. Averaging in $h$ proves
\eqref{eq:field-tilt}.

\emph{A finite family of tests.}
The bound must hold for signings chosen after seeing the matrix.
For a fixed $s$ the fields $(As)_i$ are independent across rows
and have uniformly bounded subgaussian norms by \eqref{eq:entries}.
In particular for some $\lambda>0$ and $C_0<\infty$ independent
of $s,i,N$, $\E\exp(\lambda(As)_i^2)\le C_0$.
By an exponential bound and a union bound over all $2^N$ signings,
\[
 \Pr\left\{\max_s\frac1M\sum_{i=1}^M (As)_i^2>C\right\}
 \le 2^N C_0^M e^{-\lambda MC}\longrightarrow0
\]
for sufficiently large $C$, since $\alpha>0$.
Hence with high probability all $\nu_s$ belong to the deterministic
set $\mathcal K$ of probability laws with second moment at most $C$.

The moment bound gives tightness, and lower semicontinuity of
the second moment gives weak closure. For compactness in $W_1$,
normalize the Lipschitz tests to vanish at zero. Their tails
beyond $|y|>T$ contribute at most $C/T$ uniformly, and their
restrictions to $[-T,T]$ have finite nets in the uniform norm
by equicontinuity. Extending the net functions constantly on each
tail shows that weak convergence on $\mathcal K$ implies $W_1$
convergence.
Fix $0<v<w$. Each $\nu\in\mathcal K$ with $W_1(\nu,\pi)\ge w$
admits a bounded $1$-Lipschitz $f$ with $\nu f-\pi f>v$, obtained by
truncating a witnessing test at sufficiently large absolute values.
This strict inequality holds in a neighborhood of $\nu$.
Compactness of the closed deviation set gives a finite subcover,
with tests $f_1,\ldots,f_m$. If the deviation set is empty, the
count in \eqref{eq:field-count} vanishes with high probability.

\emph{Counting deviations.}
Take $t=v/R$. For a fixed test $f_j$, every signing with
$\nu_s\ell_k\le\delta$ and $\nu_s f_j-\pi f_j>v$ contributes at
least $\exp\{M[t(\pi f_j+v)-\beta\delta]\}$ to its partition sum.
Choose $v$ close enough to $w$ that
$\alpha(w^2-v^2)/(2R)<\epsilon/4$, and use the corresponding
finite family. Fix $\beta$ large enough for all the deterministic
pressure bounds to be within $\epsilon/4$ of their limits in
\eqref{eq:field-tilt}. Then fix $\delta>0$ with
$\alpha\beta\delta<\epsilon/4$. After subtracting the logarithm
of the contribution of a single signing and dividing by $N$,
the terms involving $\pi f_j$ cancel in the limit. The change in
exponent from the tilt is
\[
 \alpha(Rt^2/2-tv)=-\frac{\alpha v^2}{2R}.
\]
The remaining $\epsilon/4$ absorbs the pressure fluctuations,
the replacement of $M/N$ by $\alpha$ and the term $(\log m)/N$
with high probability. This proves \eqref{eq:field-count}.

Below capacity, use \eqref{eq:field-count} for the numerator and
Theorem~\ref{th:count} for the denominator, each with tolerance
$\epsilon/2$. This gives \eqref{eq:uniform-fields}.
At capacity no division is needed. Since $\Sigma=0$, choosing
$\epsilon<\alpha w^2/(2R)$ makes the upper bound on the normalized
log count negative. The count must then be zero.
\end{proof}

The same argument gives a bound for \emph{all} exact solutions
at any fixed $0<\alpha<\gamma_k$. For $\xi>0$ take $w$ equal to
the right side below and $\epsilon$ small enough to make
\eqref{eq:field-count} negative. With high probability,
\begin{equation}\label{eq:all-fields}
 \max_{s:\,As\ge k\one} W_1(\nu_s,\pi_{k,q_\alpha(k)})
 \le\sqrt{2(1-q_\alpha(k))\Sigma_k(\alpha)/\alpha}+\xi .
\end{equation}
The deterministic term before $\xi$ is of order
$\sqrt{\gamma_k-\alpha}$ as $\alpha\uparrow\gamma_k$ by
\eqref{eq:entropy-response} below. Here the dimension limit
precedes the limit in the load.
\clearpage
\section{The capacity curve and the field density}\label{sec:response}

\subsection{Fields at the boundary}

How does the threshold change when we raise the margin?
The answer involves the density of fields just above $k$.
By Theorem~\ref{th:fields} we can read this density from the
fraction of rows close to the margin. We first relate it to the
derivative of the cost of one constraint at fixed overlap.

\begin{lemma}[Boundary density]\label{lem:field-law}
For $0\le q<1$ let $H=\sqrt q\,G$ and $R=1-q$.
The law $\pi_{k,q}$ in \eqref{eq:field-laws} has finite second
moment and density
\begin{equation}\label{eq:density}
 p_{k,q}(y)=\one_{\{y\ge k\}}\E\left[
 \frac{\varphi((y-H)/\sqrt R)}{\sqrt R\,\Phi((H-k)/\sqrt R)}\right].
\end{equation}
This density is continuous on $[k,\infty)$ and uniformly bounded
for $(k,q)$ in compact subsets of $\R\times[0,1)$. Its right limit
at $k$ satisfies
\begin{equation}\label{eq:dk}
 p_{k,q}(k+)=\E g_q(H)=\partial_k L_k(q)>0,\qquad
 d(k):=p_{k,q(k)}(k+).
\end{equation}
In particular $\pi_{k,q}([k,k+h])=h\,p_{k,q}(k+)+o(h)$ as
$h\downarrow0$, locally uniformly in $(k,q)$.
\end{lemma}

\begin{proof}
Conditioning on $H$ as in Section~\ref{sec:row-process} gives
the second moment bound and \eqref{eq:density}. On the stated
compact sets $R$ stays bounded away from zero. For $H\ge k$
the conditioning probability is at least $1/2$. For $H<k$ the
conditional density on $[k,\infty)$ is largest at $k$, where the
inverse Mills bound gives $C(1+|H|)$. Thus $C(1+|G|)$ dominates
the integrand in both cases. Dominated convergence gives joint
continuity in $(k,q,y-k)$ for $y-k\ge0$ and justifies differentiation
of \eqref{eq:BL} in $k$ at fixed $q$. This proves \eqref{eq:dk}.
Integrating the density over $[k,k+h]$ gives the last assertion.
\end{proof}

To measure this density, count the rows whose fields lie in a
window of width $h$ above the margin. Fix $0<\alpha\le\gamma_k$
and put $q=q_\alpha(k)$. Below capacity, draw $s$ uniformly from
the solutions, with any default signing on an infeasible matrix.
At capacity, take any sequence of signings with $\nu_s\ell_k\to0$
in probability. In either case, for each $\epsilon>0$,
\[
 \lim_{h\downarrow0}\limsup_{N\to\infty}
 \Pr\left\{\left|
 \frac{\#\{i:k\le(As)_i\le k+h\}}{Mh}-p_{k,q}(k+)
 \right|>\epsilon\right\}=0 .
\]
For fixed $h>0$, Theorem~\ref{th:fields} gives convergence of
the empirical mass of $[k,k+h]$ because the limiting law has no
atom at either endpoint. We then let $h\downarrow0$ and apply
Lemma~\ref{lem:field-law}. This argument gives no rate for windows
whose width decreases with $N$.

\paragraph{From density to sensitivity.}
The optimizer moves as the margin changes. At a stationary point
its motion contributes nothing to the first derivative of the
optimal value. To differentiate the optimizer itself, we need a
curvature bound that stays positive at capacity.

\clearpage
\subsection{Curvature and sensitivity}\label{sec:curvature}

\begin{theorem}[Analyticity and derivatives]\label{th:slope}
The storage threshold $a(k)=\gamma_k$ and its minimizing overlap
$q(k)$ are real analytic on $\R$, with
\begin{equation}\label{eq:pricek}
 \boxed{\displaystyle a'(k)=-\frac{a(k)d(k)}{L_k(q(k))}<0 .}
\end{equation}
For $0<\tau<\gamma_k$, the functions $q_\tau(k)$ and
$\Sigma_k(\tau)$ are jointly real analytic in $(\tau,k)$.
The entropy is strictly concave in $\tau$. At $q=q_\tau(k)$
and $0<\tau\le\gamma_k$ the curvature and load derivatives satisfy
\begin{equation}\label{eq:curvature}
 \begin{aligned}
 H_{\tau,k}&:=B''(q)-\tau L_k''(q)\ge
              \frac{A_0}{2(1-q)^2}>0,\\
 \partial_\tau q_\tau(k)&=\frac{L_k'(q)}{H_{\tau,k}}>0,\qquad
 \partial_\tau^2\Sigma_k(\tau)=-\frac{L_k'(q)^2}{H_{\tau,k}}<0 ,
 \end{aligned}
\end{equation}
where $A_0$ is given by \eqref{eq:profile-constants} and the
derivatives in $\tau$ at capacity are taken from the left.
\end{theorem}

\begin{proof}
First, $B(p)$ and $L_k(p)$ are real analytic for $0<p<1$ and
$k\in\R$. In the spin integrals use $uG$ as the integration
variable for $u>0$. In the row integral use
$(k-\sqrt p\,G)/\sqrt{1-p}$. Only the Gaussian densities then
depend on the parameters inside the integrals. They extend
holomorphically to a small complex neighborhood of each interior
parameter, with absolute value bounded by $C e^{-c y^2}$ in the
real integration variable $y$. The remaining factors have at
most quadratic growth. The derivative of $\E\tanh^2(uG)$ in
$u>0$ is strictly positive. The analytic implicit function theorem
applied to \eqref{eq:inner} gives analyticity of $u_p$, and hence
of $B$.

For constant paths $p<q$, only the first integral in
\eqref{eq:gap-all} contributes. Since $c-b\ge A_0$,
\begin{align*}
 2\big(B(p)-\tau L_k(p)-\Sigma_k(\tau)\big)
 &\ge A_0\int_p^q\left(\frac1{1-t}-\frac1{1-p}\right)dt\\
 &=\frac{A_0}{2(1-q)^2}(q-p)^2+o((q-p)^2)
 \qquad (p\uparrow q).
\end{align*}
The linear term on the left vanishes by stationarity. This proves
the curvature bound in \eqref{eq:curvature} for every
$0<\tau\le\gamma_k$, since $A_0>0$ even when $\Delta=0$.

The equation $B'(q)-\tau L_k'(q)=0$ now defines a locally analytic
branch. It agrees with the unique minimizer throughout the stated
domain by Section~\ref{sec:unique}. Differentiating the equation
gives $\partial_\tau q_\tau(k)$, and stationarity gives
\[
 \partial_\tau\Sigma_k(\tau)=-L_k(q),\qquad
 \partial_k\Sigma_k(\tau)=-\tau\,p_{k,q}(k+)
\]
by \eqref{eq:dk}. Differentiating the first identity once more
gives the last assertion of \eqref{eq:curvature}. Strictness follows
from \eqref{eq:scalar-derivatives}.

At capacity the analytic stationary value vanishes with nonzero
load derivative $-L_k(q(k))$. The implicit function theorem gives
analyticity of $a(k)$ and $q(k)=q_{a(k)}(k)$, with continuity
identifying the local branches. Differentiating along this zero
set gives \eqref{eq:pricek}. Above capacity the continuation
describes only a stationary value.
\end{proof}

In particular, for fixed $k$ and $q=q(k)$, as $(\alpha,\kappa)$
approaches $(a(k),k)$ with $0<\alpha\le a(\kappa)$,
\begin{equation}\label{eq:entropy-response}
 \begin{aligned}
 \Sigma_\kappa(\alpha)
   &=(a(k)-\alpha)L_k(q)-a(k)d(k)(\kappa-k)\\
   &\quad+o(|a(k)-\alpha|+|\kappa-k|).
 \end{aligned}
\end{equation}
The coefficients give the entropy loss per unit increase in
load and margin, respectively. At fixed margin,
\eqref{eq:curvature} gives the first correction. As $h\downarrow0$,
\[
 \Sigma_k(a(k)-h)=h L_k(q)
    -\frac{h^2 L_k'(q)^2}{2H_{a(k),k}}+O_k(h^3).
\]
The error estimate follows by Taylor expansion of the analytic
stationary value. In particular the entropy lies strictly below
its tangent at capacity for every sufficiently small $h>0$.

\begin{corollary}[An elementary lower bound]\label{lem:elementary}
For every $k\in\R$,
$\displaystyle a(k)\ge 1/\{\pi(k_+^2+5/4)\}$.
\end{corollary}
\begin{proof}
By monotonicity it suffices to consider $k\ge0$.
For $0\le p<1$, put $R=1-p$. The lower bound $\log(2\cosh y)\ge |y|$ gives
$B(p)\ge1/(\pi R)$. For $z\ge0$ translate the Gaussian tail and
apply Jensen's inequality to obtain
\[
 \Phi(-z)=\tfrac12 e^{-z^2/2}\E e^{-z|G|}
 \ge\tfrac12\exp(-z^2/2-\sqrt{2/\pi}\,z).
\]
Substitute $z=(k-\sqrt p\,G)_+/\sqrt R$ and bound the linear term
by $\sqrt{2/\pi}\,z\le z^2/2+1/\pi$. Taking expectations gives
$RL_k(p)\le R(\log 2+1/\pi)+k^2+p\le k^2+5/4$.
Combining the two estimates and minimizing in \eqref{eq:static}
proves the bound.
\end{proof}

\paragraph{Numerical illustration.}
Near zero margin, \eqref{eq:pricek} gives
$a(k)=a(0)-C_*k+o(|k|)$ with $C_*=a(0)d(0)/L_0(q(0))$.
Table~\ref{tab:static} reports the threshold and its negative
derivative for both signs of $k$. We used Gaussian quadrature
and one-dimensional root finding to solve \eqref{eq:inner} and
\eqref{eq:join} with $\Delta=0$. Direct nested optimization checks
the threshold estimates, and finite differences check the slopes.
The proofs use no numerical estimates.
\begin{table}[ht]
\centering
\caption{Storage thresholds and their slopes. The entries are
quadrature estimates, without interval certification.}\label{tab:static}
\begin{tabular}{@{}cccccc@{}}\toprule
$k$&$q(k)$&$a(k)$&$L_k(q(k))$&$d(k)$&$-a'(k)$\\\midrule
-2 & 0.118634 & 29.992083 & 0.023249 & 0.056174 & 72.466483\\
-1 & 0.365194 & 3.794628 & 0.198022 & 0.348354 & 6.675383\\
-0.45 & 0.483580 & 1.557652 & 0.528006 & 0.785230 & 2.316482\\
0 & 0.563949 & 0.833079 & 1.086778 & 1.411524 & 1.082016\\
0.5 & 0.638413 & 0.455665 & 2.253190 & 2.522575 & 0.510143\\
1 & 0.699885 & 0.270700 & 4.369003 & 4.227808 & 0.261952\\
2 & 0.791915 & 0.116489 & 13.862419 & 10.156506 & 0.085347\\\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{The critical overlap as the margin varies}\label{sec:monotone}

\begin{proposition}[Monotonicity of the critical overlap]\label{prop:monotone}
The critical overlap satisfies
\[
 q'(k)>0\quad(k\in\R),\qquad
 \lim_{k\to-\infty}q(k)=0,\qquad
 \lim_{k\to+\infty}q(k)=1 .
\]
In particular $k\mapsto q(k)$ is a bijection from $\R$ onto $(0,1)$.
\end{proposition}

\begin{proof}
Write $q=q(k)$ and $R=1-q$. Differentiate
$B'(q)=a(k)L_k'(q)$ along the capacity curve and substitute
\eqref{eq:pricek} and \eqref{eq:dk}. This gives
\begin{equation}\label{eq:overlap-slope}
 H_{a(k),k}\,q'(k)
 =a(k)L_k(q)
  \left.\partial_k\left(\frac{L_k'(p)}{L_k(p)}\right)\right|_{p=q}.
\end{equation}
The curvature on the left is positive. It remains to show that
the ratio on the right increases with $k$ at fixed overlap.

Set $F(z)=-\log\Phi(-z)$, $w=F'$, $u=w-z$ and $d=1-wu$.
For a standard normal conditioned to exceed $z$, $u$ is its
mean excess and $d$ its variance. The proof of
Lemma~\ref{lem:row-rate} gives $u^2>d$.
Since $w'=wu$ and $u'=-d$,
\[
 \left(F-\frac{w}{2u}\right)'=\frac w2\left(1-\frac d{u^2}\right)>0.
\]
The difference tends to zero at $-\infty$. Hence $2Fw'>w^2$,
so the derivative of $w^2/F$ is strictly positive.

Let $Z=(k-\sqrt q\,G)/\sqrt R$ and let $\mu$ be its law weighted
by $F$ and normalized to a probability measure. By
\eqref{eq:scalar-derivatives},
\[
 \frac{2R L_k'(q)}{L_k(q)}
    =\E_\mu\!\left[\frac{w(Z)^2}{F(Z)}\right].
\]
At fixed $q$, the unweighted law is $N(k/\sqrt R,q/R)$.
Differentiating its density and the normalization gives
\[
 \partial_k\left(\frac{2R L_k'(q)}{L_k(q)}\right)
    =\frac{\sqrt R}{q}\operatorname{Cov}_\mu
         \left(Z,\frac{w(Z)^2}{F(Z)}\right)>0 .
\]
The Gaussian bounds in Theorem~\ref{th:slope} justify
differentiation. The covariance is strictly positive because both
functions increase strictly and $\mu$ has a density. This proves
$q'(k)>0$ by \eqref{eq:overlap-slope}.

For the endpoint limits we use \eqref{eq:tails}, derived directly
from \eqref{eq:static} in Section~\ref{sec:tails}.
If $\lim_{K\to\infty}q(-K)>0$, then $q(-K)$
stays in a compact subinterval of $(0,1)$ by monotonicity.
There $L_{-K}(p)\sim\Phi(-K)$ uniformly, whereas the infimum of
$B$ on this subinterval exceeds $\log2$. This contradicts $a(-K)\Phi(-K)\to\log2$.
If $\lim_{K\to\infty}q(K)<1$, again the optimizers stay in a compact
subinterval of $(0,1)$. There $(1-p)L_K(p)/K^2\to1/2$ uniformly
by the Gaussian tail bounds. But $(1-p)B(p)>1/\pi$ uniformly on
this compact set, by testing $u=\sqrt{2/\pi}/(1-p)$ and using
$\log(2\cosh y)>|y|$. This contradicts $K^2a(K)\to2/\pi$.
\end{proof}

\clearpage
\subsection{Large margins of either sign}\label{sec:tails}

For large positive margins, the upper bound in
\cite[Eq.~(48)]{Stojnic13} agrees to leading order with the
algorithmic lower bound in \cite[Theorem~3.13]{LSZ}.
For large negative margins, \cite[Theorem~2.4]{LSZ} gives matching
bounds. We recover both limits from the scalar formula, taking
the dimension to infinity first. Write $K>0$ for the absolute
margin. As $K\to\infty$,
\begin{equation}\label{eq:tails}
 a(K)\sim\frac{2}{\pi K^2},\qquad
 a(-K)\sim\frac{\log 2}{\Phi(-K)} .
\end{equation}
For both signs, take $0\le p<1$ and put $R=1-p$. At positive
margin, retaining the linear term in the translated Gaussian
tail bound gives, uniformly in $p$,
$RL_K(p)\le R\log2+(K^2+p)/2+\sqrt{2R/\pi}\sqrt{K^2+p}$.
Combine this with $RB(p)\ge1/\pi$ and the upper bound from
$p\uparrow1$ in \eqref{eq:boundary} to obtain the first equivalence.

For the negative margin, put $\delta=\Phi(-K)$, $H=\sqrt p\,G$,
$z=(-K-H)/\sqrt R$ and $U=\Phi(z)$. Conditional on $H$, the
field $H+\sqrt R\,G'$ falls below $-K$ with probability $U$.
Its unconditional law is standard normal, so $\E U=\delta$.
By \eqref{eq:BL}, $L_{-K}(p)=\E[-\log(1-U)]$. To estimate its
difference from $\delta$, use
\[
 0\le-\log(1-U)-U\le C U^2+C z_+^2
\]
by Taylor expansion for $U\le1/2$ and the Gaussian tail bound
otherwise. To control the last term, observe that both deficits
below vanish for $G\ge0$, while $\sqrt p\,G\ge G$ for $G<0$.
Thus, uniformly in $p$,
\[
 R\E z_+^2\le\E(-K-G)_+^2
 \le\varphi(K)\int_0^\infty x^2 e^{-Kx}\,dx=O(\delta/K^2).
\]
Split the range of $R$ at $1/K$. For $R<1/K$, the bound
$U^2\le U$ gives $R L_{-K}(p)=o(\delta)$. Since $RB(p)\ge1/\pi$,
the ratio $B(p)/L_{-K}(p)$ exceeds $\log2/\delta$ for large $K$.

For $R\ge1/K$, draw two independent copies of $G'$ at the
same $H$. The resulting fields are standard normals of
correlation $p$, and $\E U^2$ is the probability that both
lie below $-K$. Their average
must then lie below $-K$ and has variance $1-R/2$. Hence
\[
 \E U^2\le \Phi\big(-K/\sqrt{1-R/2}\big)=o(\delta)
\]
uniformly, since the ratio of the two tails is at most
$C\exp(-K^2R/4)$. Together with the bound on $R\E z_+^2$ and
$R\ge1/K$, this yields $L_{-K}(p)=\delta(1+o(1))$. The lower
bound $B(p)\ge\log2$ gives one direction. At $p=0$ we have
$B(0)=\log2$ and $L_{-K}(0)=-\log(1-\delta)\sim\delta$,
which gives the other. The two limits and Theorem~\ref{th:slope} show
that $a$ maps $\R$ bijectively onto $(0,\infty)$.
\clearpage
\appendix
\addtocontents{toc}{\protect\addvspace{1em}}
\section{Uniform repair of small squared deficits}\label{sec:repair}

The counting argument needs one matrix event on which repair
works for every starting point. We extend the linear correction
in \cite[Section~3.1]{ZSRegular} to real target levels and retain
the distance estimates for the final rounding step
\cite[Lemma~6]{ZSRegular}. The partial coloring uses an exponential
potential as in deterministic discrepancy minimization \cite{LRR}.

A related rounding method for linear programming solutions
\cite[Section~3.2]{LSZ} adapts the edge walk of \cite[Theorem~4]{LM}.
Under the feasibility conditions in \cite[Theorems~1.1--1.2]{ZL},
state evolution describes a fixed number of linear programming
rounds.

We use $\ell^p$ norms $\|\cdot\|_p$ and Euclidean unit vectors.
Write $A_{i,:}$ for row $i$, $A_{i,S}$ for its restriction to
$S$, and $\Xi_{:j}$ for column $j$ of $\Xi$.

\begin{lemma}[Uniform correction and rounding]\label{lem:repair}
Assume independent entries satisfying \eqref{eq:entries} and
$M/N\le B_0$ for fixed $B_0\ge1$. There are constants
$a_0,c_0,C>0$ depending only on $B_0,K_0$ such that, with high
probability, both conclusions hold simultaneously for all
starting points, which may depend on the entire matrix.
\begin{enumerate}
\item Let $k_0,k_1\in\R$ with $k_0>k_1$ and let $0<\theta<1$ with
$\zeta=(1-\theta)k_0-k_1>0$. Put
$\epsilon_0=\frac14\min\{a_0\zeta,c_0\theta\}$.
For every $v\in[-1,1]^N$ with
$\|(k_0\one-Av)_+\|_2\le\epsilon_0\sqrt N$ there exists a point
\begin{equation}\label{eq:boxrepair}
 x=(1-\theta)v+\theta y,\quad y\in[-1,1]^N,\quad Ax\ge k_1\one .
\end{equation}
This point satisfies $\|x-v\|_2\le2\theta\sqrt N$ and
$r(x)\le r(v)+4\theta$, where $r(x)=1-\|x\|_2^2/N$.
\item For each fixed $0<\delta<1/4$, every $x\in[-1,1]^N$ with
$r(x)\le\delta$ admits a signing $z$ that agrees with $x$ at
every coordinate already equal to $\pm1$ and satisfies
\begin{equation}\label{eq:rounding}
 \min_i(A(z-x))_i\ge-C\sqrt\delta\,\log^2(e/\delta)-o(1),
 \qquad \|z-x\|_2\le\sqrt{Nr(x)}+O(1).
\end{equation}
The errors are uniform in $x$ for fixed $\delta$.
\end{enumerate}
Only the correction in part~1 may move a coordinate off an endpoint.
\end{lemma}

\subsection{The matrix event}

We intersect three events. The first bounds the Euclidean operator
norm by $\|A\|_{\rm op}\le C_0$, with $C_0$ depending only on
$K_0,B_0$. Its failure probability is exponentially small.
For fixed unit vectors $u\in\R^M$ and $v\in\R^N$,
independence and the centered subgaussian bound give
$\Pr\{|u^\top Av|>t\}\le2e^{-c_{K_0}Nt^2}$. Apply a union bound
over $1/4$-nets of the two unit spheres, with at most $9^{M+N}$
pairs, and absorb the approximation error $\|A\|_{\rm op}/2$.

For linear correction we need a second event on which
\begin{equation}\label{eq:smallball}
 \|A^\top u\|_1\ge c_0\sqrt N
 \quad\text{if }\|u\|_2=1,\quad \|u\|_1\le a_0\sqrt N .
\end{equation}
Fix a unit vector $u$. The independent variables $\Xi_{:j}^\top u$
have second moment one and uniformly bounded fourth moments.
By Paley--Zygmund applied to their squares, each variable has absolute
value at least $1/2$ with probability bounded below by a common
positive constant. A lower tail bound for the number
of successes gives $N^{-1/2}\|A^\top u\|_1\ge c_1>0$ with failure
probability at most $e^{-c_2N}$.

On the operator norm event, the normalized left side is
$C_0$-Lipschitz in $u$ because
$N^{-1/2}\|A^\top(u-u')\|_1\le\|A^\top(u-u')\|_2\le C_0\|u-u'\|_2$. Fix a small net radius $\omega>0$
and put $m=\min(M,\lceil\eta N\rceil)$ for small $\eta>0$.
Unit vectors supported on at most $m$ coordinates admit an
$\omega$-net of size at most $\binom{M}{m}(1+2/\omega)^m$.
Its logarithm is $O(\eta N\log(eB_0/(\eta\omega)))$ for large $N$.
If $m<M$, the squared norm outside the $m$ largest coordinates
in absolute value is at most $\|u\|_1^2/m$. Keeping those
coordinates and normalizing therefore moves $u$ by at most
$2\|u\|_1/\sqrt m$. First choose $\omega$ so that
$C_0\omega<c_1/4$, then $\eta$ so the union bound tends to zero,
and finally $a_0$ so that $2C_0a_0/\sqrt\eta<c_1/4$.
This gives \eqref{eq:smallball} with $c_0=c_1/2$.

The third event controls the loss in rounding. For every row $i$
and every nonempty set $S$ of $m$ columns we require
\begin{equation}\label{eq:rows}
 \|A_{i,S}\|_2\le \sqrt8 K_0\sqrt{(m/N)\log(eN/m)} .
\end{equation}
For fixed $i,S$, independence and the exponential Markov inequality
bound the failure probability by $2^m(eN/m)^{-8m}$. There are at
most $B_0N(eN/m)^m$ choices at each $m$. Splitting the sum over
$1\le m\le N$ at $\sqrt N$ gives total failure probability $o(1)$.
For the rest of the proof we assume all three events hold.

\subsection{Linear correction}

Use the parameters in part~1 of Lemma~\ref{lem:repair} and
put $e_v=(k_0\one-Av)_+$. Since $Av\ge k_0\one-e_v$, we have
$(1-\theta)Av-k_1\one\ge\zeta\one-(1-\theta)e_v$ for either sign
of $k_0$. Testing against a nonnegative unit vector $u$ gives
\begin{align*}
 \max_{\|y\|_\infty\le1}u^\top
 (A((1-\theta)v+\theta y)-k_1\one)
 &\ge \zeta\|u\|_1+\theta\|A^\top u\|_1-\|e_v\|_2\\
 &\ge 3\epsilon_0\sqrt N.
\end{align*}
For $\|u\|_1\le a_0\sqrt N$, the second term gives the required
bound by \eqref{eq:smallball}. Otherwise the first term suffices.
If the compact convex set of attainable differences missed the
nonnegative orthant, strict separation would give a nonnegative
unit vector for which the maximum was negative. This proves
\eqref{eq:boxrepair}. Since $v$ and $y$ lie in the cube,
$\|x-v\|_2=\theta\|y-v\|_2\le2\theta\sqrt N$, and hence
$N|r(x)-r(v)|\le\|x-v\|_2\|x+v\|_2\le4\theta N$.

\subsection{Terminal rounding}

We follow \cite[Lemma~6]{ZSRegular} in exact arithmetic.
Let $x^*$ be the input with $r(x^*)\le\delta$, $x$ the current
point and $h=1/N$ the step length. Initially and after each step,
freeze coordinates within $2h$ of either endpoint. They remain
fixed until final rounding. The other coordinates are active.

Start each stage at $x^0=x$ with active set $S$ of size $m$.
If $m\le32$, round immediately as described below. Otherwise set
\[
 \omega=\min\{1,\delta N/m\},\quad
 L=\max\{1,\lceil\log_2(16M/m)\rceil\},\quad
 \lambda=\tfrac12\sqrt{L/\omega},\quad D=5\sqrt{\omega L}.
\]
For each row, normalize its restriction to $S$ and extend by zero
outside $S$ to obtain $u_i$. Leave a zero restriction unchanged.
Write $\langle\cdot,\cdot\rangle$ for the Euclidean inner product.
Track the row displacements and their exponential potential,
\[
 d_i=\langle u_i,x-x^0\rangle,\qquad
 \Psi(x)=\sum_{i=1}^M e^{-\lambda d_i}.
\]
Keep $u_i$ and $m$ fixed during the stage. Once $d_i\le-D$, protect
row $i$ by taking all further steps in this stage orthogonal to
$u_i$. End the stage when at most $m/2$ coordinates remain active.

\emph{Choosing a step.} Suppose the stage is unfinished and at
most $m/16$ rows are protected. At this step, let $P$ be the
orthogonal projection onto vectors supported on the currently
active coordinates and orthogonal to the protected $u_i$, to
$x$ and to $x^*$. Its rank $d$ satisfies
$d\ge m/2-m/16-2\ge m/4$. Let $e_j$ be the $j$th coordinate
vector in $\R^N$. For each nonzero projection $Pe_j$,
give each direction $\pm Pe_j/\|Pe_j\|_2$ probability
$\|Pe_j\|_2^2/(2d)$. These probabilities sum to one by the trace
identity for $P$. Taking expectations over the direction $v$
alone gives $\E vv^\top=P/d$ since $\sum_j Pe_j e_j^\top P=P$. For fixed $\delta$, $\lambda h=o(1)$ uniformly
over stages. Applying $\cosh y\le1+y^2$ for $|y|\le1$ gives
\[
 \E\Psi(x+hv)\le\sum_i e^{-\lambda d_i}
      \left(1+\lambda^2h^2\frac{\|Pu_i\|_2^2}{d}\right)
 \le\Psi(x)(1+4\lambda^2h^2/m).
\]
Choose a direction whose potential is at most this bound.
The $2h$ buffer keeps the step inside the cube. Orthogonality
to $x$ and $x^*$ increases the squared norm by exactly $h^2$
while preserving the inner product with $x^*$.

\emph{Bounding the protected set.} The gain in squared norm
over any initial segment of the stage is at most $m$, since
only coordinates in $S$ move. It is also at most $\delta N$
by the initial residual. Thus the gain is at most $\omega m$,
so iteration bounds the potential by $M e^{4\lambda^2\omega}=M e^L$.
Each protected row contributes at least $e^{\lambda D}$ because
its displacement remains fixed. Even including all rows that
just crossed the threshold, the number protected is at most
$M e^{-3L/2}<m/16$, since $16M/m\le2^L$. This closes the
induction. Each step increases the squared norm by $h^2$, so the
bound $\|x\|_2^2\le N$ permits at most $N^3$ steps. Thus every
stage terminates. A crossing overshoots by at most $h$, giving
$d_i\ge-D-h$ throughout.

\emph{Accumulated loss.} Since $L\le C_{B_0}\log(eN/m)$, the
row bound \eqref{eq:rows} limits the loss in any field per stage to
\[
 C_{K_0,B_0}\sqrt{\min\{m/N,\delta\}}\log(eN/m)+O_{K_0}(h).
\]
The active set shrinks by at least half at each stage.
For $m>\delta N$ there are $O(\log(e/\delta))$ stages with
$\log(eN/m)\le\log(e/\delta)$. For $m\le\delta N$ there is
at most one stage in each interval
$(2^{-j-1}\delta N,2^{-j}\delta N]$, $j\ge0$. Summing uses
$\sum_{j\ge0}2^{-j/2}(1+j)<\infty$. The $O(h)$ errors total $o(1)$.

Finally, send each frozen coordinate to its nearest endpoint
and assign arbitrary signs to the remaining active coordinates,
of which there are at most $32$. This preserves all initial
endpoint signs and costs at most
\[
 2h\sqrt N\max_i\|A_{i,:}\|_2+64\max_{i,j}|A_{ij}|=o(1)
\]
in each field by \eqref{eq:rows}. Immediately before this operation,
$\langle x,x^*\rangle=\|x^*\|_2^2$, so
$\|x-x^*\|_2^2\le N-\|x^*\|_2^2$. The final move has norm $O(1)$.
This proves \eqref{eq:rounding} and completes the proof of
Lemma~\ref{lem:repair}.
\hfill$\square$

\paragraph{Computational scope.}
For positive rational levels and specified precision access,
see \cite[Sections~3.1--3.2]{ZSRegular}. Repair requires a point
with small squared deficit. Finding one in polynomial time
throughout the feasible range remains open even with full
matrix access.
\clearpage
\section{Correspondence with the scalar equations}\label{sec:comparison}

At fixed load the scalar saddle equations give candidate overlaps.
Setting the saddle value to zero gives a candidate threshold.
We translate these two calculations into our notation. The
comparison with nonconstant paths enters in
Section~\ref{sec:paths}.

\subsection{Saddles and zero entropy}
\paragraph{Second-level random duality.}
In \cite[Theorem~3, equations~(75)--(77)]{Stojnic}, put
$q_2^{(s)}=\psi>0$, $u=\sqrt\psi$, $\kappa=k$, $p_2=q\in(0,1)$
and $R=1-q$. The subscripts in $\psi_p,\psi_\alpha,\psi_q$
label the three maps in (75). For a standard normal $G$ write
\[
 z=\frac{\sqrt q\,G+k}{\sqrt R},\qquad m(z)=\frac{\varphi(z)}{\Phi(-z)} .
\]
The first map determines $q$ from $\psi$. Gaussian integration
by parts gives
\[
 \psi_p(\psi)=1-\frac{\E[G\tanh(uG)]}{u}
              =1-\E\sech^2(uG)=q .
\]
By \eqref{eq:inner}, $u$ maximizes the spin objective for $B(q)$.
In the second map, express the complementary error function
as $\operatorname{erfc}(x)=2\Phi(-\sqrt2\,x)$ and replace $G$
by $-G$ in the denominator to obtain
\[
 \psi_\alpha(\psi)=
 \frac{R\psi/2-\E\log(2\cosh(uG))}{\E\log\Phi(-z)}
 =\frac{B(q)}{L_k(q)}=:\tau .
\]
In the third map the ratio of the exponential to the complementary
error function, with its prefactor, equals $m(z)$. Integrating by
parts again and using $m'=m^2-zm$ gives
\begin{align*}
 \E[Gm(z)]&=\sqrt{q/R}\,\E[m(z)^2-zm(z)]\\
           &=\sqrt{qR}\,\E m(z)^2-\sqrt q\,k\,\E m(z).
\end{align*}
For the second equality, move $-(q/R)\E[Gm(z)]$ to the left
and use $R+q=1$. Hence
\[
 \psi_q(\psi)=\tau\E\frac{(G+\sqrt q\,k)m(z)}{\sqrt q\,R^{3/2}}
             =\frac{\tau}{R}\E m(z)^2=\tau\E g_q(\sqrt q\,G)^2 .
\]
In the last step, $\sqrt R\,g_q(-\sqrt q\,G)=m(z)$ and
$G$ is symmetric. Thus the fixed point $\psi_q(\psi)=\psi$
in (76) and the value in (77) give \eqref{eq:inner} and
\eqref{eq:join} with $\Delta=0$.
Direct substitution proves the converse for the scalar equations.
Theorem~3 of \cite{Stojnic} assumes the complete stationarized
fully lifted random duality framework at level two. Table~2 there
reports predictions at several margins.

\paragraph{Entropy on a stationary branch.}
Specializing the constraint recursion in
\cite[Section~8, equations~(156)--(161)]{FCB} to a hard half-line
gives the same equations. The variables $(Q,\Gamma)$ there
correspond to our $(q,\psi)$. The capacity estimate in that work
comes from setting the entropy on a selected replica-symmetric
branch to zero. Equation~\eqref{eq:fullentropy} shows that the
branch gives the minimum over all paths for $0<\tau\le a(k)$.
Theorem~\ref{th:count} identifies this minimum with the
limiting counting entropy for $0<\tau<a(k)$.

\paragraph{Fixed load.}
The variables $(q,r,\kappa,\alpha)$ in
\cite[equations~(1) and (4)]{Nakajima} correspond to
$(q,\psi,k,\tau)$ here. With our convention for the normal
distribution function, $F_q$ there equals $g_q$. The saddle equations
are \eqref{eq:inner} and the first equality of \eqref{eq:join},
and the saddle value is $B(q)-\tau L_k(q)$. For $k\ge0$,
Theorems~1--3 of \cite{Nakajima} analyze this solution up to
the endpoint
\[
 \alpha_c(k)=\frac{2}{\pi C_k},\qquad
 C_k=(1+k^2)\Phi(k)+k\varphi(k).
\]
This is the limit of $B/L_k$ as $q\uparrow1$ by
\eqref{eq:expansion}, strictly above $a(k)$ by \eqref{eq:boundary}.
For every real $k$, Section~\ref{sec:unique} proves uniqueness
on $0<\tau\le a(k)$. Nonnegativity of $B-\tau L_k$ in this range
lets us apply \eqref{eq:strict} at any interior stationary point.
At $\tau=a(k)$ the minimum is zero and \eqref{eq:fullratio}
identifies the threshold.

\subsection{A local consequence of earlier moment estimates}\label{sec:local}

For Gaussian entries at zero margin and loads just below capacity,
the conditional moment estimates combine with the Gaussian pressure
formula to give a local counting result. This argument is independent
of the proof of Theorem~\ref{th:count}.

Assume the estimates in \cite[Theorem~1.4]{DS} under Condition~1.2
of that paper, with the order of limits specified in (1.14) and
in the proof on p.~703. Fix $\alpha$ in the interval in (1.16).
Throughout this argument $N$ is the full dimension, denoted by
$N_{\rm all}$ in that proof. At the saddle overlap $p$, the
replica-symmetric value is $g=B(p)-\alpha L_0(p)>0$.
For any sufficiently small $\epsilon>0$, the estimates give a subcount
$0\le Y\le\mathcal N_N(0)$ and a conditioning $\sigma$-field
$\mathcal A$. Write $m=\E[Y\mid\mathcal A]$. On an
$\mathcal A$-measurable event of probability bounded away from
zero, the following bounds hold for some constant $C_\epsilon>0$
independent of $N$ and all large $N$,
\[
 m\ge e^{N(g-\epsilon)},\qquad
 \E[Y^2\mid\mathcal A]\le C_\epsilon m^2+
                  (e^{2Ng-N/C_\epsilon}+e^{Ng})e^{N\epsilon}.
\]
To obtain these bounds, first choose the auxiliary parameters
so that the two exponent errors in (1.15)--(1.16) are at most
$\epsilon$. Tightness then allows us to replace the random
constant by a sufficiently large $C_\epsilon$ while retaining
a probability bounded away from zero.

The conditional second moment divided by $m^2$ is at most
$C_\epsilon+2e^{3N\epsilon}$. Conditional Paley--Zygmund at
$m/2$, followed by averaging over the event above, therefore
gives, for some $c_\epsilon>0$,
\[
 \Pr\{N^{-1}\log\mathcal N_N(0)\ge g-2\epsilon\}
 \ge c_\epsilon e^{-3N\epsilon}.
\]
The lower bound can decay exponentially, but its rate can be made
arbitrarily small. To exploit this, fix $\beta>0$. The pressure
for $\widetilde f_{\beta,0}$ dominates the normalized log count and
is $\beta\sqrt M/N$-Lipschitz in the raw Gaussian matrix $\Xi$.
Indeed, for a perturbation $D$ with Frobenius norm
$\|D\|_{\rm F}=(\sum_{i,j}D_{ij}^2)^{1/2}$, each signing satisfies
$\|Ds/\sqrt N\|_1\le\sqrt M\,\|D\|_{\rm F}$.
The log of the sum changes by at most the largest change in a
log weight. The expected pressure converges by
\cite[Theorem~1.1]{FuSohn}. If its limit were below $g$ by
$b>0$, Gaussian concentration would bound the displayed
probability by $e^{-c_{\beta,b}N}$ for all large $N$ whenever
$\epsilon<b/4$, with $c_{\beta,b}>0$ independent of $\epsilon$.
Choosing $3\epsilon<c_{\beta,b}$ as well gives a contradiction.

Thus the limiting pressure is at least $g$ for every $\beta$.
By \cite[Theorem~1.7]{FuSohn} it decreases to the hard value
in counting normalization. The constant trial $p$ gives the
matching upper bound $g$. Since $g>0$, the same theorem yields
convergence in probability of the normalized log count.
The load restriction enters through the second-moment estimate.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Index of notation}
\section*{Index of notation}
\begingroup
\normalsize
\renewcommand{\arraystretch}{1.34}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Symbol & Meaning & Reference\\
\midrule
$A=\Xi/\sqrt N$ & Scaled pattern matrix with $M$ rows and $N$ columns & \eqref{eq:entries}\\
$k,\alpha,\tau$ & Margin, limiting load, variational load & Section~\ref{sec:model}\\
$B(q),L_k(q)$ & Spin term and cost of one constraint & \eqref{eq:BL}\\
$a(k)=\gamma_k,\,q(k)$ & Storage threshold and minimizing overlap & \eqref{eq:static}\\
$\Sigma_k(\tau),q_\tau(k)$ & Minimum of $B-\tau L_k$ and its minimizer & \eqref{eq:count}\\
$\mathcal F_{\tau,k}$ & Hard objective $\mathcal S+\tau V_{\infty,k}$ & \eqref{eq:quadratic}\\
$I_q(Q),\,C_{\rm opt}$ & Weighted squared deviation and optimal coefficient & \eqref{eq:quadratic}\\
$Q_{p,r}$ & Path equal to $p$ below rank $r$ and one thereafter & \eqref{eq:frozen}\\
\addlinespace
$p_N(f)$ & Pressure with potential $f$ & \eqref{eq:pressure}\\
$\mathcal S(Q),V_f(Q)$ & Spin cost and row value of an overlap path & \eqref{eq:spin}, \eqref{eq:row}\\
$V_{\infty,k}(Q)$ & Row value for the hard half-line constraint & Section~\ref{sec:fullpaths}\\
$u_q,\psi(q)$ & Optimal spin scale and its square & \eqref{eq:inner}, \eqref{eq:scalar-derivatives}\\
$P_t,g_t$ & Half-line probability and its log derivative in space & Section~\ref{sec:scalar}\\
$\Delta$ & Twice the scalar objective at the stationary point & \eqref{eq:join}\\
$X_t,Y_t$ & Spin and row martingales at variance time $t$ & \eqref{eq:process}\\
$c(t),b(t)$ & Spin and row cost rates & \eqref{eq:process}\\
$U(t),V(t)$ & Remaining weighted spin and row costs & \eqref{eq:remaining}\\
\addlinespace
$D(t)$ & Cumulative cost difference after time $q$ & \eqref{eq:cumulative}\\
$\lambda(t),J_Q(t)$ & Distribution function of $Q(u)$ and its integral & \eqref{eq:J}\\
$\chi(t),\chi_*$ & Ratio $(1-t)/J_Q(t)$ and its left limit at one & Section~\ref{sec:equality}\\
$D_i(s),D^2(s)$ & Deficit in row $i$ and mean squared deficit & \eqref{eq:gibbs}\\
$r(x)$ & Normalized residual $1-\|x\|_2^2/N$ in the cube & Lemma~\ref{lem:repair}\\
$\nu_s,\pi_{k,q}$ & Empirical field law and its limit for uniform solutions & \eqref{eq:field-laws}\\
$W_1,\ell_k$ & Wasserstein distance and clipped deficit & Theorem~\ref{th:fields}\\
$H_{\tau,k}$ & Curvature of $B-\tau L_k$ at its minimizer & \eqref{eq:curvature}\\
$d(k)$ & Boundary density of the critical field law & \eqref{eq:dk}\\
\bottomrule
\end{tabular*}
\endgroup

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Reproducibility}
\section*{Reproducibility}
For Table~\ref{tab:static}, we repeated the quadrature over
$[-10,10]$ and $[-13,13]$ in the standard normal variable.
The two runs agreed to all six decimal places shown. The numerical
checks use floating-point arithmetic. All proofs are analytic.

\phantomsection
\addcontentsline{toc}{section}{Impact Statement}
\section*{Impact Statement}
Our results describe storage, counts and fields for random patterns
with independent entries. This assumption limits their implications
for generalization and robustness on real data.

\phantomsection
\addcontentsline{toc}{section}{AI Disclosure}
\section*{AI Disclosure}
OpenAI Codex was used extensively to develop the proofs for real
margins, counting, stability, empirical fields and the scalar
optimizers. It also assisted with writing, literature searches,
proof checks, simulated reviews and numerical verification.
\begingroup
\raggedright
\phantomsection

\endgroup
\end{document}